\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,array,booktabs}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,62,102}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={Fixed-gap sample complexity of testing separable, stabilizer, and Gaussian convex hulls},
  pdfauthor={Shiwei Chen},
  pdfsubject={Quantum property testing, sample complexity, separability, stabilizer polytope, and fermionic and bosonic Gaussian convex hulls},
  pdfkeywords={quantum property testing, sample complexity, quantum separability, Schmidt number, stabilizer polytope, fermionic Gaussian states, bosonic Gaussian convex hull, quantum tomography, Lean 4}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\E}{\mathbb{E}}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Ber}{\mathrm{Ber}}
\newcommand{\rel}{\mathrm{rel}}
\newcommand{\SWAP}{\mathrm{SWAP}}
\newcommand{\SEP}{\mathrm{SEP}}
\newcommand{\STAB}{\mathrm{STAB}}
\newcommand{\FG}{\mathrm{FG}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\braket}[2]{\langle #1,#2\rangle}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title{\bfseries\LARGE Fixed-gap sample complexity of testing separable,\\
stabilizer, and Gaussian convex hulls}
\author{Shiwei Chen\\[3pt]
  \small Nanjing Tech University, Nanjing 211816, China\\
  \small \href{mailto:zabc@njtech.edu.cn}{\texttt{zabc@njtech.edu.cn}}
  \quad \small \href{https://orcid.org/0009-0001-2523-700X}{ORCID 0009-0001-2523-700X}}
\date{\normalsize December 21, 2026}

\begin{document}
\maketitle

\begin{abstract}
Given i.i.d.\ copies of an unknown mixed quantum state $\rho$, we study
exact membership versus fixed separation under arbitrary joint
measurements with no side information, deciding whether $\rho$ belongs
to the closed convex hull $K$ of a standard family of free quantum
states or is bounded away from $K$ in trace distance
$D_K(\rho)=\inf_{\sigma\in K}\|\rho-\sigma\|_1/2$ or squared fidelity
$F_K(\rho)=\sup_{\sigma\in K}\|\sqrt{\rho}\sqrt{\sigma}\|_1^2$.
At fixed nondegenerate thresholds ($D_K=0$ vs.\ $D_K\ge b$, or $F_K=1$
vs.\ $F_K\le g$), we obtain sharp balanced endpoint rates for the
following families and two-sided bounds for rectangular systems:
\begin{enumerate}
  \item Separable states ($\SEP$) and states of Schmidt number at most
        any fixed integer $\chi\ge 1$ on $\C^d\otimes\C^d$:
        $\Theta(d^3)$ copies. This determines the dimension exponent for
        fixed trace-distance separation in the FOCS~2024 question and
        Open Quantum Problem~E30; the dependence on shrinking separation
        remains unresolved here. For $v\to\infty$ and
        $u_0(\chi,\mathrm{gap})\le u\le v$, the bounds are
        $\Omega(uv^2/\log^4 v)$ and $O(uv^2)$. They match at
        $\Theta(uv^2)$ when $u\ge v^\gamma$ for fixed $\gamma>0$, with
        constants allowed to depend on $\gamma$.
  \item Stabilizer mixtures ($\STAB$) on $n$ qubits: $\Theta(2^n n^2)$
        copies.
  \item Fermionic Gaussian mixtures ($\FG$) on $n$ modes (both or fixed
        parity, ordinary or displaced orbit): $\Theta(2^n n^2\log n)$
        copies.
  \item Bosonic Gaussian mixtures (with displacement and squeezing, no
        energy bound): no finite uniform copy bound exists, already for a
        single mode.
\end{enumerate}
For fixed interior thresholds ($0<a<b<1$ or $0<g<f<1$) in finite
dimension under a subexponential covering hypothesis ($I/N\in K_N$ and
generating rays admitting trace-norm nets of size $\exp(o(N))$ at every
fixed radius), testing requires $\Omega(N^2/\log^4 N)$ copies, matching
full tomography $O(N^2)$ up to polylogarithmic factors.

Our upper bounds combine the integral pretty-good measurement entropy
increment of Grewal et al.\ with a dynamically updated quadratic
Lyapunov metric $Q_P(X)=\Tr(X T_P(X))$, signed coarse-sampling channels
for Schmidt and spin orbits that avoid fine-net penalties, and a
weighted-swap validation observable. Our lower bounds match higher
positive matrix moments inside the free cone via Markov polynomial
extrapolation, embed independent hidden directions with a common
identity reserve, and separate the entire hull with a single contraction
witness. Complementing these unrestricted-input lower bounds, we prove
full-range positive testing theorems when either the input rank $r\ge 1$
or the comparator mixture size $k\ge 1$ is bounded, including a
dimension-free fidelity reduction conditional on full-range pure-state
overlap tests in arbitrary separable Hilbert spaces and full-range
trace-distance testers for $\SEP$/Schmidt, $\STAB$, and $\FG$.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}

A central question in quantum property testing is how the sample
complexity of recognizing a structured quantum resource changes when
classical mixtures are free. For pure states, testing whether an unknown
pure state is a product state, a stabilizer state, or a fermionic or
bosonic Gaussian state requires a dimension-free number of copies ---
constant at fixed separation, with the number of copies depending on the
separation and confidence --- via swap tests, Bell-difference sampling,
or Gaussian symmetry
tests~\cite{SoleimanifarWright,GNW,YaghubiRad,IyerGauss,Briet}. Once
the unknown input is allowed to be an arbitrary mixed state $\rho$ and
the target set is the trace-norm closed convex hull $K$ of the free pure
rays, the copy cost can grow with the dimension. Even for bipartite
separability ($\SEP$) on $\C^d\otimes\C^d$, B\u{a}descu and
O'Donnell~\cite{BadescuODonnell,BadescuThesis} proved
$\Omega(d^2/\varepsilon^2)$ in the regime $C/\sqrt{d}\le\varepsilon\le 1/2$
for a sufficiently large universal $C$, while full quantum state
tomography (O'Donnell and Wright~\cite{ODonnellWright}) gives
$O(d^4/\varepsilon^2)$; closing this gap was highlighted as an open
problem at the FOCS~2024 Workshop on Recent Advances in Quantum
Learning~\cite[p.~4]{FOCS24Open} and catalogued as Open Quantum
Problem~E30~\cite{OQP_E30}.

In this paper we establish sharp fixed-gap endpoint results across all
four standard quantum resource families --- separable and
bounded-Schmidt-number states, stabilizer states, fermionic Gaussian
states, and bosonic Gaussian states --- and near-tomographic bounds at
fixed interior thresholds in the finite-dimensional families.

\subsection{Setup and main theorems}\label{sec:main-thms}

Let $\cH$ be a separable Hilbert space. A \emph{ray} is a unit vector
modulo global phase, identified with its rank-$1$ projector when forming
a convex hull. For normal states $\rho,\sigma$ on $\cH$, write
\[
  D(\rho,\sigma)\ =\ \tfrac{1}{2}\|\rho-\sigma\|_1,
  \qquad
  F(\rho,\sigma)\ =\ \|\sqrt{\rho}\sqrt{\sigma}\|_1^2
\]
for the trace distance and \emph{squared} Uhlmann fidelity. Given a
trace-norm closed convex hull $K$ generated by a nonempty family of pure
rays, define the hull distance and hull fidelity by
\[
  D_K(\rho)\ =\ \inf_{\sigma\in K} D(\rho,\sigma),
  \qquad
  F_K(\rho)\ =\ \sup_{\sigma\in K} F(\rho,\sigma).
\]
For any nonempty comparator set $L$, convex or otherwise, we use the
same infimum and supremum with $L$ in place of $K$. A testing protocol
receives $t$ identical independent copies $\rho^{\otimes t}$ of a single
unknown normal state $\rho$ and applies an arbitrary two-outcome joint
POVM (with unbounded computation and no side information; our lower
bounds also cover arbitrary adaptive measurement schedules, which induce
a single joint POVM) to decide a promise problem with worst-case error
at most $1/3$. All logarithms in proofs are natural ($\ln$) unless a
base is written explicitly.

\begin{theorem}[Sharp endpoint sample complexity]\label{thm:endpoint}
Fix any feasible endpoint promise: either trace distance $D_K(\rho)=0$
versus $D_K(\rho)\ge b$ with $0<b<1$, or squared fidelity $F_K(\rho)=1$
versus $F_K(\rho)\le g$ with $0<g<1$. For worst-case error at most $1/3$
under arbitrary joint POVMs, with constants depending on the fixed
threshold, on the fixed integer Schmidt number $\chi\ge 1$ when present,
and on $\gamma$ in the polynomial aspect-ratio regime, the following
asymptotic bounds hold as $d,v,n\to\infty$:
\begin{enumerate}
  \item \emph{Separability and fixed Schmidt number:} On
        $\C^d\otimes\C^d$, testing $\SEP$ or the convex hull of states
        of Schmidt number at most $\chi\ge 1$ requires $\Theta(d^3)$
        copies. More generally, on $\C^u\otimes\C^v$ with
        $u_0(\chi,\mathrm{threshold})\le u\le v$, the complexity is
        $O(uv^2)$ and $\Omega(uv^2/\log^4 v)$, and the logarithm vanishes
        --- giving the rate $\Theta(uv^2)$ --- whenever
        $u\ge v^\gamma$ for any fixed $\gamma>0$.
  \item \emph{Stabilizer convex hull ($\STAB$):} On $n$ qubits, testing
        the stabilizer polytope requires $\Theta(2^n n^2)$ copies.
  \item \emph{Fermionic Gaussian convex hull ($\FG$):} On $n$ fermionic
        modes --- whether taking the ordinary even orbit, the ordinary
        odd orbit, the union of the two ordinary orbits before taking
        the hull, or the displaced orbit generated by linear and
        quadratic Majorana operators --- testing the convex hull
        requires $\Theta(2^n n^2\log n)$ copies.
  \item \emph{Bosonic Gaussian convex hull:} With arbitrary displacement
        and squeezing and no energy bound, no finite uniform copy bound
        exists, already for a single bosonic mode.
\end{enumerate}
\end{theorem}

Several structural conventions in Theorem~\ref{thm:endpoint} merit
explicit note. First, for both fermionic and bosonic Gaussian families,
taking the trace-norm closed convex hull of all \emph{mixed} Gaussian
density operators in the specified family (imposing the same support
restriction in a single-sector statement) yields the exact same hull $K$
as taking the closed convex hull of pure Gaussian rays: every mixed
Gaussian state diagonalizes via a Gaussian unitary into a product of
thermal modes (for displaced fermionic mixed states, see
\cite[Theorem~III.3 and Appendix~D]{LyuBu}), which decomposes into
occupation eigenstates for fermions (of the same parity when the input
has definite parity) and into mixtures of coherent states for bosons (a
thermal oscillator with mean photon number $v>0$ has radial Gaussian
distribution $e^{-|z|^2/v}\,d^2z/(\pi v)$ over coherent rays,
reproducing the thermal weights $v^j/(1+v)^{j+1}$, with vacuum covering
$v=0$). Second, for fermions, a single Majorana operator exchanges the
even and odd parity orbits, so transporting our even-sector lower-bound
construction by one Majorana handles the odd-sector hull, and our
even-sector witnesses apply equally to single-sector and unrestricted
inputs. For the displaced fermionic Gaussian orbit generated by linear
and quadratic Majoranas, we use the following parity-coordinate form of
the extra-mode construction (cf.\ \cite[Definition~V.1 and
Theorem~V.1]{LyuBu}) and verify its orbit image directly:
$Jx=\ket{0}\Pi_+ x + \ket{1}\Pi_- x$ is unitary onto the even sector of
$n+1$ modes, where $(Y\otimes I)(Z\otimes c_j)J=J\,i c_j$ and
$(Z\otimes c_j)(Z\otimes c_k)J=J c_j c_k$ carry the quadratic
generators fixing the first real coordinate to $i c_j$ and $c_j c_k$;
since the vacuum stabilizer contains $U(n+1)$ acting transitively on
unit vectors in $\R^{2n+2}$, right multiplication brings any spin
rotation to one fixing the first coordinate while preserving the vacuum
ray image, identifying the pure orbits and hence their convex hulls and
both metrics identically (and transporting the $(n+1)$-mode lower-bound
construction back by $J^*$ handles displaced targets). Third, at the
degenerate outer endpoints $b=1$ or $g=0$, the far promise is empty for
spanning families (every nonzero state has strictly positive overlap
with some spanning ray, and $D\le\sqrt{1-F}$); in the single-sector
fermionic target with unrestricted inputs, zero fidelity means support
in the opposite sector, which a single-copy parity measurement decides
immediately.

Next, moving from exact membership to any fixed positive interior
threshold raises the sample complexity nearly to full state tomography.

\begin{theorem}[Interior thresholds approach tomography]\label{thm:interior}
Let $K_N$ be a sequence of closed convex hulls of states on
$N$-dimensional Hilbert spaces such that $I/N\in K_N$ and, for every
fixed trace-distance radius $\delta>0$, the generating pure rays admit a
$\delta$-net of size $\exp(o(N))$ at every fixed radius. Then for every
fixed interior promise --- either $D_K(\rho)\le a$ versus
$D_K(\rho)\ge b$ ($0<a<b<1$) or $F_K(\rho)\ge f$ versus
$F_K(\rho)\le g$ ($0<g<f<1$) --- testing requires
\[
  \Omega\big(N^2/\log^4 N\big)
\]
copies. For inputs on the given $N$-dimensional space, tomography gives
$O(N^2)$ copies. The lower bound also applies to unrestricted inputs on
a larger separable space if some $N$-dimensional $V_N$ satisfies
$P_{V_N}/N\in K_N$ and the projected unit representatives of the
generators have vector-norm nets in the unit ball of size $\exp(o(N))$
at every fixed radius. This extension gives the same upper bound when
the input is promised to be supported on the known $V_N$. In particular,
interior testing requires $\Omega(d^4/\log^4 d)$ vs.\ $O(d^4)$ for
$\SEP$ and fixed $\chi$ on $\C^d\otimes\C^d$, and $\Omega(4^n/n^4)$ vs.\
$O(4^n)$ for $\STAB$ and $\FG$ on $n$ qubits or modes. A separate
channel argument below gives impossibility for one bosonic mode.
\end{theorem}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.34\textwidth} >{\raggedright\arraybackslash}p{0.32\textwidth} >{\raggedright\arraybackslash}p{0.27\textwidth}@{}}
\toprule
Convex hull and system size & Endpoint copies & Interior copies \\
\midrule
$\SEP$ on $\C^d\otimes\C^d$ (also Schmidt $\le\chi$) & $\Theta(d^3)$ & $\Omega(d^4/\log^4 d)$, $O(d^4)$ \\
$\SEP$ / Schmidt $\le\chi$ on $\C^u\otimes\C^v$ ($u_0(\chi,\mathrm{gap})\le u\le v$) & $O(uv^2)$ vs.\ $\Omega(uv^2/\log^4 v)$; $\Theta(uv^2)$ if $u\ge v^\gamma$ & $\Omega(u^2v^2/\log^4(uv))$, $O(u^2v^2)$ \\
$\STAB$ on $n$ qubits & $\Theta(2^n n^2)$ & $\Omega(4^n/n^4)$, $O(4^n)$ \\
Ordinary and displaced $\FG$ on $n$ modes & $\Theta(2^n n^2\log n)$ & $\Omega(4^n/n^4)$, $O(4^n)$ \\
Bosonic Gaussian hull ($\ge 1$ mode, no energy bound) & No finite uniform bound & No finite uniform bound \\
\bottomrule
\end{tabular}
\caption{Fixed-gap copy bounds under arbitrary joint POVMs for feasible trace-distance or squared-fidelity promises. In the rectangular row, $u$ is sufficiently large in terms of the gap and $\chi$.}
\label{tab:rates}
\end{table}

For the finite-dimensional families just listed, the unrestricted rates
exclude dimension-independent testing at fixed gap. The next results
give positive regimes under additional hypotheses.

\begin{theorem}[Full-range fidelity compiler under rank or term caps]\label{thm:pos-fid}
Let $\cH$ be a separable (possibly infinite-dimensional) Hilbert space
and let $S$ be a nonempty set of pure rays with closed convex hull $K$.
Suppose there exists a dimension-free pure-input tester deciding
$h(v):=\sup_{s\in S}|\braket{v}{s}|^2\ge f$ versus $h(v)\le g$ for every
choice of thresholds $0<g<f\le 1$, with the same polynomial bound
$\operatorname{poly}(1/(f-g))$ (possibly also polynomial in fixed
structural parameters such as a Schmidt bound $\chi$) and worst-case
error at most $1/3$ on the promise. Then for all thresholds
$0<g<f\le 1$ with gap $\Delta=f-g>0$:
\begin{enumerate}
  \item For inputs $\rho$ of rank at most an integer $r\ge 1$, testing
        $F_K(\rho)\ge f$ versus $F_K(\rho)\le g$ against the entire
        closed convex hull $K$ can be done with at most
        $\operatorname{poly}(r,1/\Delta)$ copies (times any polynomial
        dependence on fixed structural parameters from the pure-input
        tester), independent of $\dim\cH$.
  \item For inputs $\rho$ of arbitrary (possibly infinite) rank, testing
        $F_{K_k}(\rho)\ge f$ versus $F_{K_k}(\rho)\le g$ against the set
        $K_k$ of convex combinations of at most $k\ge 1$ rays in $S$ can
        be done with at most $\operatorname{poly}(k,1/\Delta)$ copies
        (again preserving any polynomial parameter dependence from the
        pure-input tester), independent of $\dim\cH$.
\end{enumerate}
\end{theorem}

\begin{corollary}[Conditional fidelity applications]\label{cor:pilots}
For each family separately ($\SEP$/Schmidt, $\STAB$, $\FG$, and bosonic
Gaussian), if its pure-ray overlap admits the full-range polynomial
tester in Theorem~\ref{thm:pos-fid}, then both fidelity bounds there
hold for that family. For bipartite Schmidt rank at most $\chi$, the
premise follows from spectrum estimation. The endpoint or
restricted-tolerance results cited in the introduction alone do not
supply this premise for stabilizer or Gaussian rays.
\end{corollary}

To verify the bipartite Schmidt-rank assertion in
Corollary~\ref{cor:pilots}, observe that for a pure bipartite state
$\ket{v}\in\cH_A\otimes\cH_B$, the maximum squared overlap $h(v)$ with
Schmidt-rank-$\le\chi$ rays equals the sum of the largest $\chi$
eigenvalues of its reduced state $\rho_A$. In finite dimension,
\cite[Corollary~1.8]{ODonnellWright} estimates the sorted spectrum of
$\rho_A$ in total variation distance to error $O(\Delta)$ using
$O(\chi^2/\Delta^2)$ copies, choosing the error small enough that the
top-$\chi$ sum changes by less than $\Delta/3$ (padding by zeros for
small dimensions). On an infinite-dimensional separable space, compress
each local factor onto an increasing sequence of finite-dimensional
spans with the omitted mass mapped to a fixed unit vector: for every
fixed pure input the compressed states converge in trace norm and
$h(v)$ is trace-norm continuous by its variational formula, so running
the finite-dimensional tester at thresholds $(f-\Delta/4,g+\Delta/4)$
on a common copy budget and taking a weak-$*$ cluster point of the
pulled-back effects in the compact effect interval of the dual of trace
class yields a single dimension-free pilot (including $\chi=1$).

Because Fuchs--van de Graaf inequalities do not preserve arbitrary pairs
of tolerant trace thresholds $0<a<b<1$, full-range trace-distance
testing requires a dedicated coherent compression argument.

\begin{theorem}[Full-range trace-distance testing under rank or term caps]\label{thm:pos-trace}
Fix integers $r,k,\chi\ge 1$ and arbitrary trace-distance thresholds
$0\le a<b<1$ with gap $\Delta=b-a>0$. In each capped clause below, both
distances are to $K_k$, the set of mixtures of at most $k$ generating
pure-ray projectors with nonnegative weights summing to one.
\begin{enumerate}
  \item \emph{Separability and fixed Schmidt number ($\SEP$/$\chi$):} On
        arbitrary (possibly infinite-dimensional) separable bipartite
        spaces $\cH_A\otimes\cH_B$, testing $D_K(\rho)\le a$ versus
        $D_K(\rho)\ge b$ requires at most $\operatorname{poly}(r,\chi,1/\Delta)$
        copies for inputs of rank at most $r$, and at most
        $\operatorname{poly}(k,\chi,1/\Delta)$ copies for arbitrary-rank
        inputs against comparators in $K_k$.
  \item \emph{Stabilizer and fermionic Gaussian hulls ($\STAB$ and $\FG$):}
        On $n$ qubits or $n$ modes, testing $D_K(\rho)\le a$ versus
        $D_K(\rho)\ge b$ requires at most $\operatorname{poly}(n,r,1/\Delta)$
        copies for inputs of rank at most $r$, and at most
        $\operatorname{poly}(n,k,1/\Delta)$ copies for arbitrary-rank
        inputs against comparators in $K_k$.
\end{enumerate}
\end{theorem}

Questions left open by these bounds include the logarithmic loss for
rectangular systems, the optimal logarithmic factor in the interior
regime ($\Omega(N^2/\log^4 N)$ vs.\ $O(N^2)$), optimal shrinking-gap
dependence as $b-a\to 0$, a dimension-free trace compiler from an
arbitrary black-box pure-ray pilot alone, and a bounded-rank
trace-distance theorem for the energy-unbounded bosonic Gaussian hull.

\subsection{Comparison with prior work}\label{sec:prior}

\emph{Separability and bounded-rank separability.}
For unrestricted bipartite inputs on $\C^d\otimes\C^d$, B\u{a}descu and
O'Donnell~\cite{BadescuODonnell,BadescuThesis} proved
$\Omega(d^2/\varepsilon^2)$ in the regime $C/\sqrt{d}\le\varepsilon\le 1/2$
for a sufficiently large universal $C$, while O'Donnell--Wright
tomography~\cite{ODonnellWright} gives $O(d^4/\varepsilon^2)$.
Theorem~\ref{thm:endpoint}(1) determines the dimension exponent for
fixed trace-distance separation in the FOCS~2024
question~\cite[p.~4]{FOCS24Open} and Open Quantum
Problem~E30~\cite{OQP_E30}; the dependence on shrinking separation
remains unresolved here. For the special case of \emph{finite-dimensional
bounded-input-rank $\SEP$ endpoint testing} ($a=0$ or $f=1$, $\chi=1$),
Bernasconi and Malavolta~\cite[Theorem~7.1]{BernasconiMalavolta}
recently established a polynomial dimension-reduction theorem in
Frobenius norm: because $\operatorname{rank}(\rho)\le r$ forces the
positive spectral projection $E=1_{(0,\infty)}(\rho-\sigma)$ to have rank
at most $r$, one has $D(\rho,\sigma)=\Tr(E(\rho-\sigma))\le\sqrt{r}
\|\rho-\sigma\|_2$, so combining~\cite[Theorem~7.1]{BernasconiMalavolta}
with small-space tomography already yields a dimension-free polynomial
test for the finite-dimensional bounded-rank $\SEP$ endpoint. However,
Frobenius conversion does not preserve positive interior trace thresholds
$a>0$ (since $D\le a$ gives $\|\rho-\sigma\|_2\le\sqrt{2}\,a$, which
need not be below $b/\sqrt{r}$), nor does it treat general
Schmidt-number hulls $\chi\ge 2$, arbitrary-rank $k$-term-capped
comparators, or infinite-dimensional spaces. Theorem~\ref{thm:pos-trace}
handles these trace promises, and Theorem~\ref{thm:pos-fid} handles the
fidelity versions whenever its pure-input hypothesis holds.

\emph{Stabilizer and Gaussian hulls.}
Prior work on mixed-state magic and Gaussianity has focused on bounded
second R\'enyi entropy promises~\cite{HaugTarabunga}, fixed families of
single-copy observables in a random-state model~\cite{LiuLiu},
computational hardness under the exponential time hypothesis~\cite{LEO},
resource-monotone promises~\cite{Bansal}, testing membership in the
non-convex Gaussian family itself or under energy
promises~\cite{Bittel,Girardi}, one-sided hull
witnesses~\cite{Tarabunga,DPZ}, or agnostic learning with pure
comparison states, including product states (with exponential
inverse-gap tolerance in~\cite{BHN}), tensor networks, and
energy-dependent bosonic Gaussian learning~\cite{Arulandu,BHN,CVdPC}.
Theorems~\ref{thm:endpoint} and~\ref{thm:interior} establish sharp
fixed-gap endpoint results and near-tomographic bounds at fixed interior
thresholds in the finite-dimensional families under unrestricted joint
POVMs.

\emph{Technical ingredients and credits.}
Our upper-bound argument (Section~\ref{sec:upper}) builds directly on the
integral pretty-good measurement and entropy-increment inequality of
Grewal, Pelecanos, Spilecki, Tang, and
Wright~\cite[Lemmas~3.2 and~4.8--4.10]{GPSTW}; our
Lemma~\ref{lem:pgm-post} is the one-bit posterior consequence of their
lemmas. Our validation observable generalizes the quantum $\chi^2$
statistic of B\u{a}descu, O'Donnell, and Wright~\cite[Section~6]{BOW} to
a reference metric $P$ distinct from the candidate $\sigma$; the key new
ingredients are learning in an adaptively updated quadratic metric $Q_P$
and signed coarse-sampling channels for Schmidt and spin orbits that
remove fine-net overheads. Our lower-bound construction
(Sections~\ref{sec:cone}--\ref{sec:boson}) adapts the directional
replacement framework of Wang~\cite[Section~3, especially Lemma~3.4, and
Theorem~1.5]{Wang} (and cf.\ Chen, Gao, and Wang~\cite{CGW} for
estimating trace distance between two unknown states) from scalar
weights to positive matrix-valued moments matched inside a free cone,
group-specific orbit tilts, and a single contraction witness controlling
the entire convex hull. In Sections~\ref{sec:pos-fid}--\ref{sec:pos-trace},
our positive compilers combine the convex-roof fidelity identity of
Streltsov, Kampermann, and Bru\ss{}~\cite{SKB}, the common random
purification principle (see~\cite{TWZ,WW} and the references in
Corollary~1.2 of~\cite{WW}), quantum OR aggregation~\cite{HLM}, and
unknown-isometry twirling (cf.\ Lowe and Tan~\cite[Theorem~1.1]{LoweTan}
in finite dimension) with a coherent vertical compression and swap
spectral filter.

\section{Adaptive quadratic metrics and coarse sampling}\label{sec:upper}

Work in finite dimension $N$. For a positive definite density operator
$P$, define the symmetric multiplication map $L_P(H)=(PH+HP)/2$, its
inverse $T_P=L_P^{-1}$, and the quadratic form on Hermitian matrices
\begin{equation}\label{eq:QP-def}
  Q_P(X)\ =\ \Tr\big(X T_P(X)\big)
         \ =\ \sup_{H=H^*}\big\{2\Tr(XH)-\Tr(PH^2)\big\}.
\end{equation}
Completing the square $\Tr(PH^2)-2\Tr(XH)+\Tr(XT_P(X))
=\Tr(P(H-T_P(X))^2)\ge 0$ proves~\eqref{eq:QP-def}. In an eigenbasis of
$P$ with eigenvalues $p_i>0$, $T_P$ multiplies entry $(i,j)$ by
$2/(p_i+p_j)$, and $T_P(X)=2\int_0^\infty e^{-sP}Xe^{-sP}\,ds$ shows
that $T_P$ is completely positive. If $P\succeq I/(cN)$, then
$T_P(I)=P^{-1}\preceq cNI$ and $Q_P(X)\le cN\|X\|_2^2$. Taking multiples
of the sign of $X$ in~\eqref{eq:QP-def} and comparing quadratic
penalties yield the two fundamental domination bounds
\begin{equation}\label{eq:QP-dom}
  \|X\|_1^2\ \le\ Q_P(X),
  \qquad
  P'\succeq P/c\ \Longrightarrow\ Q_{P'}(X)\ \le\ c\,Q_P(X).
\end{equation}
In particular, $P'\succeq\sigma/c$ implies $Q_{P'}(\sigma)\le c$ for any
state $\sigma$ (including singular $\sigma$, by Cauchy--Schwarz in the
dual formula).

\subsection{A prior-weighted measurement inequality}\label{sec:pgm}

Let $p$ be a finite prior on states $\{\rho_x\}$ (discarding zero-mass
labels) and let $T\ge 1$ be an integer. On $j\ge 1$ copies,
put $S_j=\sum_x p_x\rho_x^{\otimes j}$ and define the integral
pretty-good measurement (PGM) POVM
\[
  M_y\ =\ \cD_{S_j}\big(p_y\rho_y^{\otimes j}\big),
  \qquad
  \cD_S(Z)\ =\ \int_0^\infty (S+tI)^{-1}Z(S+tI)^{-1}\,dt
\]
on $\supp(S_j)$, completed arbitrarily on $\ker(S_j)$. Since
$\cD_S(S)=I_{\supp(S)}$, $\{M_y\}$ is a valid POVM. When $X\sim p$ is
the true label and $Y$ is the outcome, the joint law
$\Pr(X=x,Y=y\mid j)=p_x p_y\Tr(\rho_x^{\otimes j}\cD_{S_j}(\rho_y^{\otimes j}))$
is symmetric in $(x,y)$ by cyclicity of trace through the two identical
resolvents, so $Y$ also has marginal $p$. Now draw $j$ uniformly from
$\{T,\dots,2T-1\}$, apply $\{M_y\}$ on $j$ copies, write
$\widehat\rho=\rho_Y$, and set $\bar\rho_x=\E[\widehat\rho\mid X=x]$
(averaging over both $j$ and $Y$).

\begin{lemma}[One-bit posterior consequence of Grewal et al.~\cite{GPSTW}]\label{lem:pgm-post}
Let $Z$ be any classical label drawn conditionally on $X$, independently
of the measurement outcome $(j,Y)$ given $X$, and associate a POVM
effect $0\preceq A_z\preceq I$ with each label $z$. Then
\begin{equation}\label{eq:pgm-kl}
  \E_{X,Z}\,d_{\Ber}\big(\Tr(A_Z\rho_X)\,\|\,\Tr(A_Z\bar\rho_X)\big)
  \ \le\ \frac{I(X:Z)+\ln 2}{T},
\end{equation}
where $d_{\Ber}$ is binary relative entropy (in nats) and $I(X:Z)$ is
classical mutual information.
\end{lemma}

\begin{proof}
This is the one-bit posterior consequence of
\cite[Lemmas~3.2 and~4.8--4.10]{GPSTW}; we include the self-contained
derivation for completeness. Fix one effect $A$ and let $B_x$ denote the
induced diagonal Bernoulli state on one classical bit. Put
$S_j^+=\sum_x p_x\rho_x^{\otimes j}\otimes B_x$ and consider the quantum
relative-entropy increment
\[
  \Delta_x(j)\ =\ D_\rel(\rho_x^{\otimes j}\otimes B_x\,\|\,S_j^+)
                 -D_\rel(\rho_x^{\otimes j}\,\|\,S_j).
\]
For each bit outcome $b\in\{0,1\}$ with $B_x(b)>0$, let $C$ be the
corresponding block of $S_j^+$ and $\omega=\rho_x^{\otimes j}$. Since
$h(W)=\Tr(\omega\ln W)$ is concave on positive operators with
Fr\'echet derivative $\Tr(\omega\cD_{S_j}(\cdot))$ at $S_j$ (by the
resolvent formula for $\ln$), the tangent inequality at $S_j$ evaluated
at $uC$ ($u>0$) gives $h(C)-h(S_j)\le u m - 1 - \ln u$ where
$m=\Tr(\omega\cD_{S_j}(C))>0$; minimizing at $u=1/m$ yields
\[
  \Tr\big(\omega(\ln C-\ln S_j)\big)\ \le\ \ln\Tr\big(\omega\cD_{S_j}(C)\big)
\]
(approaching singular blocks via $C+\zeta S_j$ as $\zeta\downarrow 0$,
sandwiched between $C+\zeta\lambda_{\min}(S_j)I$ and $C+\zeta\|S_j\|I$,
omitting zero-probability bits). Weighting by $B_x(b)$ and summing over
$b\in\{0,1\}$ shows that $\Delta_x(j)$ bounds from below
$d_{\Ber}(\Tr(A\rho_x)\,\|\,\sum_y\Pr(Y=y\mid x,j)\Tr(A\rho_y))$.

Now let $q\ll p$ be any shifted prior (specifically, the posterior
$p(\cdot\mid z)$ for fixed $z$, while the measurement prior $p$ remains
fixed throughout the calculation). Expanding the logarithms gives
\[
  \E_{X\sim q}\Delta_X(j)
  \ =\ I_q(X:B\mid Q^j) + d_j^+ - d_j,
\]
where $Q^j$ is the $j$-copy quantum register,
$d_j=D_\rel(S_j(q)\,\|\,S_j(p))$, and
$d_j^+=D_\rel(S_j^+(q)\,\|\,S_j^+(p))$. By data processing (measuring
the $(j+1)$-st copy with $A$ produces $S_j^+$, and discarding the bit
produces $S_j$), we have $d_j\le d_j^+\le d_{j+1}$. Telescoping over
$j=T,\dots,2T-1$ yields $\sum_{j=T}^{2T-1}(d_j^+-d_j)\le d_{2T}-d_T
\le D_\rel(q\,\|\,p)$. For the first term, conditional independence
gives $I_q(X:B\mid Q^j)=H_q(B\mid Q^j)-H_q(B\mid X)$; measuring the $j$
previous copies with the same bit effect $A$ can only increase
$H_q(B\mid Q^j)$ by data processing, so summing over $j=T,\dots,2T-1$
yields at most $I_q(X:B^{2T})-I_q(X:B^T)$.

Because the empirical success count $K_j$ is sufficient for i.i.d.\
Bernoulli trials (all bitstrings of a fixed Hamming weight are equally
likely), $I_q(X:B^{2T})-I_q(X:B^T)=[H_q(K_{2T})-H_q(K_T)]
-[H_q(K_{2T}\mid X)-H_q(K_T\mid X)]$. Conditioned on $X$, adding an
independent count cannot decrease entropy, so $H_q(K_{2T}\mid X)\ge
H_q(K_T\mid X)$. For the unconditional counts, restricting $K_{2T}$ to a
uniform random $T$-subset is a hypergeometric channel sending the uniform
law on $\{0,\dots,2T\}$ to the uniform law on $\{0,\dots,T\}$ (realized
by mixing a uniform $\mathrm{Beta}(1,1)$ Bernoulli parameter). Data
processing for relative entropy against the uniform law gives
$\ln(T+1)-H_q(K_T)\le\ln(2T+1)-H_q(K_{2T})$, hence
$H_q(K_{2T})-H_q(K_T)\le\ln((2T+1)/(T+1))\le\ln 2$.

Combining both pieces, averaging over $j\in\{T,\dots,2T-1\}$ using
convexity of $d_{\Ber}$ in its second argument, setting $q=p(\cdot\mid z)$,
and integrating over $z$ (so $\E_Z D_\rel(p(\cdot\mid Z)\,\|\,p)=I(X:Z)$)
proves~\eqref{eq:pgm-kl}. For general label spaces, all effects depend
measurably on $z$ and posterior probabilities are defined almost surely.
\end{proof}

\subsection{Learning in the current metric and coarse sampling channels}\label{sec:coarse}

Let $P\succeq I/(cN)$ and $R=\E[Q_P(\rho_X)]$. Suppose the prior $p$ is
supported on free states admitting a signed latent representation with
fixed constants $C,c\ge 1$ and common finite coefficients $\{b_l\}$:
\begin{align}
  \rho_x\ &=\ \sum_l b_l\,\E[W_{Z_l}\mid X=x]+E_x,
  \qquad \sum_l |b_l|\le C,\quad 0\preceq W_z\preceq CI,\quad \|E_x\|_1\le\xi/N,\nonumber\\
  I(X:Z_l)\ &\le\ H,\qquad \E Q_P\big(\E[W_{Z_l}\mid X]\big)\le CR,\qquad H\ge 1.\label{eq:rep-assump}
\end{align}
By symmetry of the joint law $(X,Y)$ of the integral PGM and
self-adjointness of $T_P$,
\begin{equation}\label{eq:risk-step}
  \E Q_P(\rho_X-\widehat\rho)
  \ =\ 2\E\Tr\big(\rho_X T_P(\rho_X-\bar\rho_X)\big)
  \ \le\ C_1\Big(\sqrt{\frac{NHR}{T}}+\xi\Big).
\end{equation}
Indeed, substitute~\eqref{eq:rep-assump} for the first factor $\rho_X$.
For each $l$, $A_z=T_P(W_z)/(cCN)$ satisfies $0\preceq A_z\preceq I$;
setting $p'=\Tr(A_{Z_l}\rho_X)$ and $q'=\Tr(A_{Z_l}\bar\rho_X)$, Jensen's
inequality on the log affinity bounds $(\sqrt{p'}-\sqrt{q'})^2\le
d_{\Ber}(p'\,\|\,q')$. Applying Cauchy--Schwarz via
$|p'-q'|=|\sqrt{p'}-\sqrt{q'}|(\sqrt{p'}+\sqrt{q'})$ together with
Lemma~\ref{lem:pgm-post} gives
$\E|p'-q'|\le\sqrt{2\E(p'+q')(H+\ln 2)/T}$. By Cauchy--Schwarz in the
inner product $Q_P$ and convexity of $Q_P$ (since $\bar\rho_X$ is a
conditional expectation of $\widehat\rho\sim p$),
$cCN\,\E(p'+q')=\E\braket{\E[W_{Z_l}\mid X]}{\rho_X+\bar\rho_X}_{Q_P}
\le 2\sqrt{CR}\sqrt{R}$. Meanwhile the residual satisfies
$|\Tr(E_x T_P(\rho_x-\bar\rho_x))|\le 2cN\|E_x\|_1\le 2c\xi$. Rescaling
and summing $|b_l|$ proves~\eqref{eq:risk-step}.

For a finite dictionary of $M$ pure rays (such as $\STAB$, which has
$M\le 2^{O(n^2)}$ rays by enumerating signed generator sets), simply
sampling an atom in a convex decomposition of $\rho_x$ satisfies
\eqref{eq:rep-assump} with $\xi=0$ and $H=1+\ln M=O(n^2)$. For $\SEP$ and $\FG$, a direct fine net at precision $\xi/N$ would pay an
extra $\log N$ factor (a direct fine net for fixed Schmidt rank costs
$O_\chi((u+v)\log(N/\xi))$ in log size, and the spin construction costs
$O(n^2\log(nN/\xi))$). We eliminate this factor by signed
coarse-sampling channels.

\begin{lemma}[Coarse sampling for $\SEP$ and fixed Schmidt number $\chi$]\label{lem:coarse-sep}
Let $\cH=\C^u\otimes\C^v$ ($u,v\ge 2$, $N=uv$), let $0<\xi\le 1$, and
let $P\succeq I/(cN)$ satisfy $\cA(P)\preceq 2P$ and $\cB(P)\preceq 2P$,
where $\cA,\cB$ denote the conditional expectations replacing the first
or second subsystem by its maximally mixed state. Then every prior on
states of Schmidt number at most $\chi\ge 1$ satisfies~\eqref{eq:rep-assump}
with $H=O_\chi(u+v+\ln(N/\xi))$.
\end{lemma}

\begin{proof}
Replace $\chi$ by $\chi'=\min(\chi,u,v)$ if needed (completing Schmidt
lists with zero coefficients and orthonormal extensions). Because $\cA$
is a unital self-adjoint conditional expectation,
$(\cA H)^2\preceq\cA(H^2)$, so plugging into~\eqref{eq:QP-def} with
$\cA(P)\preceq 2P$ gives $Q_P(\cA X)\le 2Q_P(X)$ and likewise
$Q_P(\cB X)\le 2Q_P(X)$, hence $Q_P(\cA\cB X)\le 4Q_P(X)$.

First, for any unit vector $e\in\C^h$ ($h\ge 2$), we sample a random unit
vector $w\in\C^h$ with $\E w=e/\sqrt{2}$ and $\E(ww^*)=(ee^*+I/h)/2$ at
relative entropy $O(h)$ against uniform Haar sphere measure: condition
$x=|\braket{e}{w}|^2$ of density $(h-1)(1-x)^{h-2}$ on $x\ge 1/2$ (which
has probability $2^{1-h}$ and conditional mean
$\E[x\mid x\ge 1/2]=(h+1)/(2h)$, so every transverse coordinate has
second moment $1/(2h)$), choose an independent uniform transverse
direction, and replace the longitudinal phase of $\braket{e}{w}$ by a
uniform phase in $[-\theta,\theta]$, where $\theta\in(0,\pi)$ is the
unique solution to
$\sin\theta/\theta=1/(\sqrt{2}\,\E[\sqrt{x}\mid x\ge 1/2])$.
Since $\sqrt{x}-1/\sqrt{2}\ge (x-1/2)/2$ gives
$\E\sqrt{x}-1/\sqrt{2}\ge 1/(4h)$ and $1-\sin\theta/\theta\le\theta^2/6$,
we have $\theta\ge\sqrt{3/(2h)}$. The relative entropy against Haar
measure is $(h-1)\ln 2+\ln(\pi/\theta)=O(h)$.

Given a pure atom $\ket{\psi}=\sum_{i=1}^{\chi'} s_i\ket{e_i}\otimes\ket{f_i}$,
draw independent vectors $w_i$ around $e_i$ and $z_i$ around $f_i$, and
set $W=\ket{w}\bra{w}$ where $\ket{w}=\sum_i s_i\ket{w_i}\otimes\ket{z_i}$
(so $0\preceq W\preceq\chi' I$). Diagonal terms ($i=j$) use the second
moments and off-diagonal terms ($i\ne j$) use the product of the first
moments, yielding
\[
  \E W\ =\ \cC(\ket{\psi}\bra{\psi}),
  \qquad
  \cC\ =\ \frac{(I+\cA)(I+\cB)}{4},
  \qquad
  \cC^{-1}\ =\ (2I-\cA)(2I-\cB).
\]
Sample an atom of $\rho_x$, draw the random vectors $(w_i,z_i)$, and
round the Schmidt coefficients $s_i$ down to a grid of mesh
$\xi/(100\chi^2 N)$, supplying only $(w_i,z_i)$ and the gridded
coefficients as the label $Z$. The label excludes the exact Schmidt
bases. Rounding changes $\ket{w}$ by at most $\xi/(100\chi N)$ and $W$
in trace norm by at most $\xi/(50\sqrt{\chi}N)$. Compare the label law
to the product of Haar sphere laws and the uniform law on coefficient
grids: the sum of the cap costs plus the log grid cardinality bounds
$I(X:Z)\le O_\chi(u+v+\ln(N/\xi))$ by convexity. For each of the four
inputs $D\rho_x$ ($D\in\{I,\cA,\cB,\cA\cB\}$), write its rounded
conditional mean as $\cC D\rho_x+E$. Convexity and the bounds on the
replacement maps give $Q_P(\cC D\rho_x)\le 4Q_P(\rho_x)$, since every
summand is again one of those four maps; also
$Q_P(E)\le cN\|E\|_1^2=O_c(\xi^2/N)$. Using $R\ge 1$, the squared
triangle inequality, and coefficients $4,-2,-2,1$ from $\cC^{-1}$
(total variation $9$, keeping total residual below $\xi/N$)
satisfies~\eqref{eq:rep-assump}.
\end{proof}

\begin{lemma}[Coarse sampling for ordinary fermionic Gaussian states]\label{lem:coarse-fg}
Work on the full $n$-mode Fock space ($N=2^n$, restricting afterwards to
either parity sector if desired) for the ordinary fermionic Gaussian
orbits. There exist two random Gaussian unitary
channels $\cB_+,\cB_-$ and constants $b_+,b_-\ge 0$ with $b_+-b_-=1$,
$b_++b_-\le 50/31$, such that if $\cB_\pm(P)\preceq 4P$, then every
prior on $\FG$ satisfies~\eqref{eq:rep-assump} with $\xi=0$ and
$H=O(n^2\ln(n+1))$.
\end{lemma}

\begin{proof}
Every real orthogonal transformation in $SO(2n)$ decomposes into
$m=\binom{2n}{2}$ coordinate plane rotations in a fixed elimination
order, whose Spin lifts $\exp(\theta c_i c_j/2)$ have operator
derivative norm $1/2$. Gridding each angle at mesh $O(1/m)$ and
including both double-cover lifts covers $\mathrm{Spin}(2n)$ by
operator-norm balls of radius below $1/10$ using $\exp(O(n^2\ln(n+1)))$
balls. By Haar translation invariance, the Haar ball
$\|U-I\|_\op\le 1/10$ has measure $\exp(-O(n^2\ln(n+1)))$.

Draw $U$ from Haar measure conditioned on $\|U-I\|_\op\le 1/10$, and
conjugate $U$ by a uniformly random Majorana monomial $c_a$
($a\in\{0,1\}^{2n}$); because conjugation is a group automorphism
preserving the ball, the density relative to Haar remains bounded by the
reciprocal ball mass. Expand $U$ in the full Majorana basis
$\{c_a : a\in\{0,1\}^{2n}\}$, orthonormal for $2^{-n}\Tr(A^*B)$. Only
even masks have nonzero coefficients in $U$. For masks $a,b$,
conjugating $c_a$ by $c_b$ multiplies by the character
$\chi_a(b)=(-1)^{|a||b|-|a\cap b|}$. These $2^{2n}$ characters are
distinct (their binary pairing matrix $I+J\pmod 2$ is invertible in even
dimension $2n$), so averaging over $b$ cancels all cross terms on full
Fock space. The identity coefficient satisfies
$|2^{-n}\Tr U|\ge 1-\|U-I\|_\op\ge 9/10$, so the twirled conjugation
channel has the exact form
\[
  \cL(X)\ =\ \alpha X + (1-\alpha)\cR(X),
  \qquad \alpha\ \ge\ (9/10)^2\ =\ 81/100,
\]
where $\cR$ is a convex mixture of Gaussian unitary conjugations.

Set $q=(1-\alpha)/\alpha\le 19/81<1$. Expanding
$\cL^{-1}=\alpha^{-1}\sum_{j\ge 0}(-q)^j\cR^j$ and grouping even and odd
terms in $\rho=\cL\cL^{-1}(\rho)$ writes
$\rho=b_+\cB_+(\rho)-b_-\cB_-(\rho)$ with
$b_+=\alpha/(2\alpha-1)$, $b_-=(1-\alpha)/(2\alpha-1)$
($b_++b_-=1/(2\alpha-1)\le 50/31$), where each $\cB_\pm$ is a random
Gaussian unitary channel ending with $\cL$ (if $\alpha=1$, set $b_-=0$
and $\cB_+=\cL$, keeping the same final smoothing). For a free input
$\rho_x$, sample one pure Gaussian atom, apply the random unitary of
$\cB_\pm$, and emit \emph{only the final pure ray} as the label $Z$.
Conditioning on the starting ray and earlier unitaries, the pushforward
density of $Z$ against the uniform orbit measure (half of each parity
sector) is bounded by twice the reciprocal ball mass, so
$I(X:Z)\le O(n^2\ln(n+1))$. Finally, since $\cB_\pm$ is a random unitary
channel and $\cB_\pm(P)\preceq 4P$, the Schwarz inequality
$\cB_\pm^*(H)^2\preceq\cB_\pm^*(H^2)$ in~\eqref{eq:QP-def} gives
$Q_P(\cB_\pm X)\le 4Q_P(X)$, establishing~\eqref{eq:rep-assump} with
$\xi=0$.
\end{proof}

\subsection{Metric iteration, weighted-swap validation, and proof of upper bounds}\label{sec:upper-proof}

We now assemble the endpoint upper bounds of Theorem~\ref{thm:endpoint}.
Start at $P_0=I/N$, so $R_0=\E Q_{P_0}(\rho_X)\le N$. At stage
$j=0,\dots,J-1$ (with $J=\ceil{\log_2\log_2(2N)}$ and
$T_j=\ceil{NH\,2^{j-J}}$), run the integral PGM of Section~\ref{sec:pgm}
with respect to the conditional prior given past outcomes, obtaining
estimate $\widehat\rho_j$, and update the metric $P_j\mapsto P_{j+1}$ by
forming $P_{\mathrm{avg}}=(P_j+\widehat\rho_j+I/N)/3$ and setting:
\begin{itemize}
  \item $P_{j+1}=P_{\mathrm{avg}}$ for $\STAB$;
  \item $P_{j+1}=\cC(P_{\mathrm{avg}})$ for $\SEP$/Schmidt (so
        $\cA\cC\preceq 2\cC$ and $\cB\cC\preceq 2\cC$ maintain the
        hypotheses of Lemma~\ref{lem:coarse-sep}, and
        $P_{j+1}\succeq P_{\mathrm{avg}}/4$);
  \item $P_{j+1}=\sum_{m\ge 0}2^{-m-1}\cB^m(P_{\mathrm{avg}})$ with
        $\cB=(\cB_++\cB_-)/2$ for $\FG$ (so
        $P_{j+1}\succeq P_{\mathrm{avg}}/2$ and
        $\cB_\pm(P_{j+1})\preceq 2\cB(P_{j+1})\preceq 4P_{j+1}$,
        maintaining Lemma~\ref{lem:coarse-fg}).
\end{itemize}
In all three cases, $P_{j+1}$ dominates $P_j,\widehat\rho_j,I/N$ each
divided by $12$, so~\eqref{eq:QP-dom} and the triangle inequality give
$Q_{P_{j+1}}(\rho_X)\le 24 Q_{P_j}(\rho_X-\widehat\rho_j)+24$. Averaging
\eqref{eq:risk-step} over histories and applying Jensen's inequality
yields the recursion (for $R_j=\E Q_{P_j}(\rho_X)\ge 1$ and $\xi\le 1$)
\begin{equation}\label{eq:R-rec}
  R_{j+1}\ \le\ C_4\Big(1+\sqrt{\frac{NH R_j}{T_j}}\Big),
  \qquad R_0\ \le\ N.
\end{equation}
Taking logarithms gives
$\ln R_{j+1}\le\ln(2C_4)+\frac{1}{2}(\ln R_j+(J-j)\ln 2)$. Unrolling
from $j=0$ to $J$ discounts $\ln R_0\le\ln N$ by $2^{-J}\le 1/\log_2(2N)$
while $\sum_{k\ge 1}k2^{-k}=2$, yielding $R_J=O(1)$ after
$\sum_{j<J}(2T_j-1)=O(NH)$ total copies.

Run one more integral PGM at $P_J$ with parameter
$T=\ceil{C_5 NH/\varepsilon^4}$ (using at most $2T-1$ fresh copies) and
$\xi\le\min(1,\varepsilon^2/(40C_1))$ (for fixed $\varepsilon>0$, so
$H=O_\chi(u+v)$ for $\SEP$ at fixed gap; for $N=1$, set $J=0$ with a
trivial decision when the far promise is empty). By~\eqref{eq:risk-step}
and Markov's inequality, the final candidate $\sigma=\widehat\rho\in K$
satisfies $Q_P(\rho-\sigma)\le\varepsilon^2$ with Bayes probability at
least $19/20$.

\begin{lemma}[Weighted-swap validation observable]\label{lem:wswap}
Let $P\succeq I/(cN)$ ($c\ge 1$) be a known positive definite density
and let $\sigma$ be a known state. In an eigenbasis of $P$ with
eigenvalues $p_i$, define the two-copy Hermitian operator
$W_P\ket{ij}=2(p_i+p_j)^{-1}\ket{ji}$ and
\[
  U\ =\ W_P - T_P(\sigma)\otimes I - I\otimes T_P(\sigma) + Q_P(\sigma)I.
\]
On $s\ge 2$ fresh copies of an unknown state $\rho$, let $\overline{U}$
be the average of $U$ over all $\binom{s}{2}$ unordered pairs of slots.
Then $\Tr(\overline{U}\rho^{\otimes s})=q:=Q_P(\rho-\sigma)$ and, with
$C_6=C_6(c)$ (for instance $C_6=64c^2$),
\begin{equation}\label{eq:wswap-var}
  \operatorname{Var}_{\rho^{\otimes s}}(\overline{U})
  \ \le\ C_6\Big(\frac{N^2}{s^2}+\frac{Nq}{s}\Big).
\end{equation}
\end{lemma}

\begin{proof}
Contracting one slot of $W_P$ against $\rho$ produces $T_P(\rho)$, so
$\Tr(U(\rho\otimes\rho))=Q_P(\rho)-2\Tr(\rho T_P(\sigma))+Q_P(\sigma)
=Q_P(\rho-\sigma)=q$. Expanding $\operatorname{Var}(\overline{U})$ over
ordered pairs of unordered pairs of slots: disjoint pairs contribute
zero covariance; the $\binom{s}{2}$ equal pairs each have
$\|U\|_\op\le 4cN$, contributing at most $16c^2N^2/\binom{s}{2}$; and
for any two pairs sharing one slot (say $(1,2)$ and $(2,3)$),
contracting slots $1$ and $3$ against $\rho$ leaves
$D=T_P(\rho-\sigma)+c_0 I$ (with $c_0=Q_P(\sigma)-\Tr(\rho T_P(\sigma))$)
in slot $2$ on both factors, yielding covariance
$\Tr(\rho D^2)-(\Tr\rho D)^2=\operatorname{Var}_\rho(T_P(\rho-\sigma))
\le\Tr[(T_P(\rho-\sigma))^2]$. In the eigenbasis of $P$, setting
$X=\rho-\sigma$ gives
\[
  \Tr\big[(T_P X)^2\big]
  \ =\ \sum_{i,j}\frac{4|X_{ij}|^2}{(p_i+p_j)^2}
  \ \le\ cN\sum_{i,j}\frac{2|X_{ij}|^2}{p_i+p_j}
  \ =\ cN Q_P(X)
  \ =\ cNq.
\]
Weighting by the $2(s-2)\binom{s}{2}$ overlapping pairs divided by
$\binom{s}{2}^2$ gives~\eqref{eq:wswap-var}.
\end{proof}

\begin{proof}[Proof of the upper bounds in Theorem~\ref{thm:endpoint}]
Take $\varepsilon=b$ for trace distance or $\varepsilon=1-\sqrt{g}$ for
squared fidelity (since $D(\rho,\sigma)\ge 1-\sqrt{F(\rho,\sigma)}$
by Fuchs--van de Graaf, and $F_K=1$ implies $D_K=0$ by closure). Given
any finite prior on the promise sets, train the adaptive metric sequence
above on its yes-conditional prior (always rejecting if the yes prior is
empty, and on a null history using a fixed free candidate and $P=I/N$), and
validate the resulting candidate $\sigma\in K$ on $s=\ceil{C_7 N/\varepsilon^2}$
fresh copies using Lemma~\ref{lem:wswap} with acceptance threshold
$2\varepsilon^2$. On yes inputs with $q\le\varepsilon^2$, Chebyshev's
inequality bounds rejection probability by $1/20$; on every no input,
\eqref{eq:QP-dom} forces $q=Q_P(\rho-\sigma)\ge 4D(\rho,\sigma)^2\ge
4\varepsilon^2$ for every $\sigma\in K$, so the threshold margin is at
least $q/2$ and~\eqref{eq:wswap-var} bounds false acceptance by $1/20$.
Hence every finite prior admits a joint POVM on a common budget
$O(NH/\varepsilon^4)$ copies with Bayes error at most $1/10$. For every
finite subset of the promise sets, von Neumann minimax produces a single
effect $0\preceq E\preceq I$ with worst-case error $\le 1/10$; since the
effect interval $\{0\preceq E\preceq I\}$ in finite dimension is compact
and each constraint is closed, the finite intersection property yields a
single worst-case test for the full promise sets. Plugging in
$H=O_\chi(u+v)$ ($N=uv$), $H=O(n^2)$ ($N=2^n$), and $H=O(n^2\ln(n+1))$
($N=2^n$) proves all upper bounds of Theorem~\ref{thm:endpoint}.
\end{proof}

\section{Matrix moment matching and random embeddings}\label{sec:cone}

We first prove a moment-matching result for a fixed cone. Call the
nonnegative scalar multiples of $K$ (including $0$) the \emph{free cone}.

\begin{lemma}[Positive matrix moment matching inside a cone]\label{lem:cone-moment}
Fix a finite-dimensional real vector space $\mathcal{V}$ of Hermitian
matrices in which the closed free cone $\mathcal{K}\subseteq\mathcal{V}$
has nonempty interior. Let $\mu_+$ be a probability measure supported on
a bounded subset of $\mathcal{K}$ and $\mu_-$ a probability measure
supported on a bounded subset of positive semidefinite matrices in
$\mathcal{V}$, sharing the same first moment
$\int X\,d\mu_+(X)=\int X\,d\mu_-(X)$ of trace $1$. Then for every
$\eta\in(0,1/10)$ and every integer $h\ge 2$, there exist probability
laws of random positive semidefinite matrices $X_+,X_-$ in $\mathcal{V}$
such that
\begin{equation}\label{eq:moment-match}
  \E\big[X_+^{\otimes j}\big]\ =\ \E\big[X_-^{\otimes j}\big]
  \qquad (0\le j\le h),
  \qquad
  0\ \le\ \Tr(X_\pm)\ \le\ R\ =\ C_\eta h^2,
\end{equation}
where $C_\eta$ may also depend on $\mathcal{V}$, the chosen cone ball,
and the original support bound, uniformly in $h$. Moreover, each of
$X_+,X_-$ draws from the original law $\mu_\pm$ on a designated branch
of probability $1/(1+m)$ where $0\le m\le\eta/2$, and otherwise draws a
correction inside the free cone $\mathcal{K}$ with unconditional
expected trace at most $\eta$. In particular, $X_+$ is supported
entirely inside $\mathcal{K}$ and $\E\Tr(X_\pm)\le 1+\eta$.
\end{lemma}

\begin{proof}
Consider the real vector space $\mathcal{P}_h$ of polynomials of total
degree at most $h$ on $\mathcal{V}$, and define the linear functional
$L(P)=\int P\,d(\mu_--\mu_+)$, which vanishes on all affine functions by
equality of first moments. Let $\mathcal{K}_R=\{X\in\mathcal{K}:
\Tr(X)\le R\}$ and norm $\mathcal{P}_h$ by
$\|P\|=\sup_{X\in\mathcal{K}_R}|P(X)|/(1+\Tr(X))$ (a genuine norm
because $\mathcal{K}$ has nonempty interior). Assume $\|P\|\le 1$.

Fix a closed Euclidean ball $B_0\subseteq\mathcal{K}$ of positive radius
contained in $\{\Tr(X)\le 1\}$. For any $Y\in B_0$, the univariate
polynomial $Q(t)=(P(tY)-P(0))/t$ has degree at most $h-1$ and satisfies
$|Q(t)|\le (2+t)/t\le 3$ on $[1,R]$. By Markov's polynomial inequality
on $[0,R]$, $\|Q'\|_{L^\infty([0,R])}\le (2h^2/R)\|Q\|_{L^\infty([0,R])}$.
Comparing any point in $[0,1]$ to $t=1$ gives
$\|Q\|_\infty\le 3+(2h^2/R)\|Q\|_\infty$, so $\|Q\|_\infty\le 6$ whenever
$R\ge 4h^2$. Iterating Markov's inequality on successive derivatives at
$t=0$ bounds the $j$-th homogeneous part $P_j$ of $P$ on $B_0$ by
\[
  |P_j(Y)|\ \le\ 6\,\frac{(2h^2/R)^{j-1}}{(j-1)!}
  \qquad (j\ge 1,\ Y\in B_0).
\]
Now let $X$ lie in the bounded supports of $\mu_\pm$, and restrict $P_j$
to the affine line through the center $Y_0$ of $B_0$ and $X$
(parameterized so $Y_0$ is at $0$ and $X$ is at $1$). A uniform interval
$[-s,s]$ ($s>0$ depending only on $B_0$ and the original support bound)
stays inside $B_0$. Lagrange interpolation at the $j+1$ equally spaced
nodes in $[-s,s]$ has $i$-th denominator $(2s/j)^j i!(j-i)!$ and
numerator at most $(1+s)^j$, so the sum of absolute interpolation
weights is at most $((1+s)j/s)^j/j!\le (e(1+s)/s)^j=C^j$. Hence
$|P_j(X)|\le 6C^j(2h^2/R)^{j-1}/(j-1)!$. Since $L$ kills $P_0$ and $P_1$,
summing $j\ge 2$ yields $|L(P)|\le 12C(e^{2Ch^2/R}-1)\le\eta$ for
$R=C_\eta h^2$ with
$C_\eta\ge\max\{4,B_*,2C/\ln(1+\eta/(12C))\}$, where $B_*$ bounds both
original traces.

In the dual space $\mathcal{P}_h^*$, the unit ball of $\|\cdot\|^*$ is
the compact symmetric convex hull of the normalized point evaluations
$\pm\mathrm{ev}_X/(1+\Tr(X))$ ($X\in\mathcal{K}_R$). Representing
$L/\eta$ as a finite convex combination and absorbing denominators gives
a finite signed measure $\nu=\nu^+-\nu^-$ supported on $\mathcal{K}_R$
with $\int(1+\Tr(X))\,d|\nu|\le\eta$ and $\int P\,d\nu=L(P)$ for all
$P\in\mathcal{P}_h$. Testing on $P\equiv 1$ gives
$\nu^+(\mathcal{K}_R)-\nu^-(\mathcal{K}_R)=L(1)=0$, so both positive
parts share the same total mass $m\le\eta/2$. Setting
$X_+\sim(\mu_++\nu^+)/(1+m)$ and $X_-\sim(\mu_-+\nu^-)/(1+m)$ matches
all real-coordinate monomials through degree $h$, hence all complex
tensor entries in~\eqref{eq:moment-match}.
\end{proof}

\subsection{Free cores and the common-reserve replacement lemma}\label{sec:reserve}

To apply Lemma~\ref{lem:cone-moment} to each endpoint family in
Theorem~\ref{thm:endpoint}, we choose a \emph{fixed} finite core before
sending the ambient system size to infinity, carrying a free maximally
mixed state $\tau_{\mathrm{core}}$ (taken as $\mu_+$) and a Haar-symmetrized
pure resource state $\ket{\psi}\bra{\psi}$ (taken as $\mu_-$) whose
squared overlap with every core free ray is at most an arbitrarily small
prescribed $\delta>0$:
\begin{itemize}
  \item \emph{$\SEP$/Schmidt $\chi$:} An $r\times r$ bipartite core with
        a maximally entangled state $\ket{\psi}$ randomized by local
        unitaries; by Schmidt truncation, $\delta=\chi/r$, and product
        projectors span all Hermitians by polarization, so $\SEP$ has
        nonempty interior.
  \item \emph{$\STAB$:} A $k$-qubit core with the Clifford group; joint
        eigenbases of maximal commuting Pauli families span all
        Hermitians and depolarize under Clifford twirling.
  \item \emph{$\FG$:} The even-parity sector of $k$ modes with
        $\mathrm{Spin}(2k)$; pairing the indices of any even Majorana
        monomial and its complement separately diagonalizes it in a
        Gaussian occupation basis, so Gaussian projectors span all
        even-sector Hermitians and even monomials (being spin unitaries
        up to phase) act irreducibly and depolarize.
\end{itemize}
In the last two cases, a Haar unit vector in core dimension $N_0$ has
squared overlap $\ge x$ with a fixed ray with probability $(1-x)^{N_0-1}$,
so a union bound with threshold $\delta/2$ over all stabilizer rays or a
trace-distance $\delta/4$-net of fermionic Gaussian rays (enlarging $k$
until its log size is less than $-(N_0-1)\ln(1-\delta/2)$) produces
$\ket{\psi}$ with overlap $\le\delta$ for sufficiently large fixed $k$. Moreover, embedding each core into the
ambient space by local isometries or vacuum padding preserves freeness,
and the normalized projection of any ambient free ray onto the core (when
nonzero) remains a core free ray: local projections preserve Schmidt rank;
vacuum $Z$-postselection updates stabilizer generators cleanly; and for
an even Gaussian ray with nonzero projection onto the retained modes,
flipping an occupied retained pattern to vacuum puts the ray in the
skew-exponential chart $\propto\exp(\sum_{i<j}B_{ij}a_i^\dagger a_j^\dagger)\ket{0}$
(whose annihilation block must be invertible since a pure-creation
annihilator would kill the nonzero vacuum component), where vacuum
postselection simply restricts $B$, while odd rays project to zero onto
the even core.

Now let $N$ be the working Hilbert dimension ($N=uv$ for $\SEP$,
$N=2^n$ for $\STAB$, and $N=2^{n-1}$ for the even sector of $\FG$) and
$\tau=I/N$. Draw $M=\floor{\kappa N}$ independent random isometric
embeddings $V_1,\dots,V_M$ of the core (via Haar local unitaries,
uniform Cliffords, or Haar spin rotations) and independent copies
$X_1,\dots,X_M$ of $X_+$ (on the plus ensemble) or $X_-$ (on the minus
ensemble). Set $Y_i=V_i X_i V_i^*$, $Z_i=Y_i-\Tr(Y_i)\tau$, and
$\lambda=(1-4\eta)/M$, and form
\begin{equation}\label{eq:ensemble-def}
  \rho\ =\ \tau + \lambda\sum_{i=1}^M Z_i,
\end{equation}
replacing $\rho$ by the fallback state $\tau$ whenever
$\lambda\sum_{i=1}^M\Tr(Y_i)>1-\eta$. Because $\E\Tr(Y_i)\le 1+\eta$ and
$(1-4\eta)(1+\eta)\le 1-3\eta$, Hoeffding's inequality bounds the
fallback probability (uniformly across all hybrids replacing atoms one by
one) by $\exp(-c_\eta M/R^2)$. Every state $\rho$ is positive
semidefinite, and on the plus side of the endpoint construction every
$\rho$ lies in the free hull $K$.

\begin{lemma}[Common-reserve hybrid replacement]\label{lem:reserve}
Let $\Omega_\pm=\E_\pm[\rho^{\otimes t}]$ for $t$ copies of the random
state~\eqref{eq:ensemble-def}, and let $V,V'$ be two independent draws
of the random embedding isometry. Define
\[
  Z_*\ =\ \|V^*V'\|_\op^2,
  \qquad
  B\ =\ R^2(Z_*+1/N),
  \qquad
  w\ =\ \frac{tN\lambda^2}{\eta}.
\]
Then whenever $\lambda R\le\eta$,
\begin{equation}\label{eq:reserve-bound}
  D(\Omega_+,\Omega_-)
  \ \le\ M\left[e^{-c_\eta M/R^2}
         +\left(\E_{V,V'}\sum_{j>h}\frac{(wB)^j}{j!}\right)^{1/2}\right].
\end{equation}
\end{lemma}

\begin{proof}
Replace one atom law $X_i$ from plus to minus at a time, conditioning on
all other atoms. Let $d=\lambda\sum_{l\ne i}\Tr(Y_l)$. By Hoeffding,
$\Pr(d>1-2\eta)\le e^{-c_\eta M/R^2}$ (where trace distance is at most
$1$). On the good event $d\le 1-2\eta$, since $\lambda\Tr(Y_i)\le\lambda
R\le\eta$, the fallback is never triggered under either replacement law,
and we decompose
\[
  \rho\ =\ (1-\eta)\sigma_{\mathrm{fix}} + \eta\big(\tau+(\lambda/\eta)Z_i\big),
\]
where $\sigma_{\mathrm{fix}}=(1-\eta)^{-1}((1-\eta-d)\tau+\lambda
\sum_{l\ne i}Y_l)$ is a fixed positive state independent of $X_i,V_i$,
and $\tau+(\lambda/\eta)Z_i$ is a genuine state of trace $1$. Expanding
$\rho^{\otimes t}$ reveals a random subset of $s\sim\mathrm{Bin}(t,\eta)$
variable slots (revealing the subset can only increase trace distance).

Conditioned on $s$, let $A_s$ be the difference of the two averaged
variable-slot $s$-copy states. By Hilbert--Schmidt Cauchy--Schwarz,
$D_s=\|A_s\|_1/2\le\frac{1}{2}\sqrt{N^s\Tr(A_s^2)}$. Expanding
$N^s\Tr(A_s^2)$ gives a double integral of
$(1+N(\lambda/\eta)^2\Tr(ZZ'))^s$ against independent embeddings and the
signed law $\Delta\nu=\cL(X_+)-\cL(X_-)=(\mu_++\nu^+-\mu_--\nu^-)/(1+m)$
in each matrix variable. Since $\Tr Z=0$, there are no linear cross
terms in the single-slot Hilbert--Schmidt kernel. Conditional on both
embeddings, Lemma~\ref{lem:cone-moment} cancels all powers through $h$.
Positivity gives $|\Tr(ZZ')|=|\Tr(YY')-\Tr(Y)\Tr(Y')/N|\le R^2(Z_*+1/N)=B$.
Bounding the four unsigned sign combinations (compensating the factor
$1/4$ from $(1/2)^2$), applying Jensen to move $\E_s$ inside the square
root, and using the exact binomial identity
$\E_s\binom{s}{j}[N(\lambda/\eta)^2]^j=\binom{t}{j}(N\lambda^2/\eta)^j
\le w^j/j!$ proves~\eqref{eq:reserve-bound} after summing the $M$
hybrid steps.
\end{proof}

\section{Sharp endpoint lower bounds}\label{sec:lower-endpoint}

Set $H=v$ for $\SEP$/Schmidt on $\C^u\otimes\C^v$ ($u\le v$), $H=n^2$
for $\STAB$, and $H=n^2\ln(n+1)$ for $\FG$. We derive the exponential
moment bounds on $Z_*$ for all three symmetry groups, prove
indistinguishability, and construct the uniform whole-hull witness.

\subsection{Orbit overlap moments}\label{sec:orbits}

In the qubit and fermionic cores, every standard occupation/computational
basis column is an ambient free ray, so
$Z_*=\|V^*V'\|_\op^2\le\|V^*V'\|_2^2$ is bounded by a fixed finite sum
of squared free-ray overlaps $U=|\braket{s_0}{g s_0}|^2$.

\begin{lemma}[Orbit overlap tails and tilted moments]\label{lem:orbits}
There exists an absolute constant $\beta>0$ (and constants $C_p$
depending on $p$ and the fixed core) such that:
\begin{enumerate}
  \item For $\STAB$ ($H=n^2$, $N=2^n$) and $\FG$ ($H=n^2\ln(n+1)$,
        $N=2^{n-1}$), every fixed $A,c>0$ satisfies
        $\Pr(U>c n^{-A})\le e^{-c_0 H}$ for an absolute $c_0>0$ and
        large $n$, and for every fixed integer $p\ge 0$,
        \begin{equation}\label{eq:stab-fg-tilt}
          \E\big[(Z_*+1/N)^p e^{\beta H(Z_*+1/N)}\big]
          \ \le\ C_p(n+1)^{C_p}N^{-p}.
        \end{equation}
  \item For $\SEP$ and fixed Schmidt number $\chi$ on $\C^u\otimes\C^v$
        ($u\le v$, $N=uv$), writing $Z_*=W_u W_v$ for independent local
        subspace squared operator overlaps, every fixed integer $p\ge 0$
        satisfies
        \begin{equation}\label{eq:sep-tilt}
          \E\big[(Z_*+1/N)^p e^{\beta v(Z_*+1/N)}\big]
          \ \le\ C_p N^{-p},
        \end{equation}
        For a fixed query of Schmidt rank at most $\chi$, enlarge its
        two local supports to fixed $r$-planes, with projections
        $E_A,E_B$. Set $\widetilde{W}_u=\|E_A V_A\|_\op^2$ and
        $\widetilde{W}_v=\|E_B V_B\|_\op^2$. They have the same joint
        law as $(W_u,W_v)$ by Haar invariance, and the query's squared
        overlap with the random signal is at most
        $(\chi/r)\widetilde{W}_u\widetilde{W}_v$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{$\STAB$.} Expanding two stabilizer rank-$1$ projectors in the
Pauli basis gives $U\le 2^{j-n}$, where $j$ is the intersection
dimension of their unsigned Lagrangian subspaces in $\mathbb{F}_2^{2n}$.
By Clifford transitivity, counting isotropic vectors and quotienting by
perpendiculars shows there are $\prod_{i=1}^n(2^i+1)$ Lagrangians, and a
fixed $s$-subspace of the reference Lagrangian lies in a fraction
$1/\prod_{i=n-s+1}^n(2^i+1)$ of them. The reference contains at most
$C 2^{s(n-s)}$ subspaces of dimension $s$, so
$\Pr(j\ge s)\le C 2^{-s(s+1)/2}$. For $U>c n^{-A}$ we need
$j\ge n-O_{A,c}(\log n)$, giving $\Pr(U>cn^{-A})\le e^{-c_0 n^2}$ and fixed
moments $\E U^p=O_p(2^{-pn})$.

\emph{$\FG$.} For $n\ge 2$, rotate the fixed even Gaussian ray to vacuum. Under a Haar
spin rotation, the probability of finding vacuum on mode~$1$ is
$(1+x)/2$, where $x$ is one entry of the random orthogonal complex
structure $J$ in $\R^{2n}$. By invariance under the stabilizer of the
first coordinate, the image vector is uniform on the sphere in the
$(2n-1)$-dimensional orthogonal complement, so $x$ has density
proportional to $(1-x^2)^{n-2}$, meaning $(1+x)/2\sim\mathrm{Beta}(n-1,n-1)$.
Conditioned on this value, the normalized postselected state on the
remaining $n-1$ modes is even Gaussian (Section~\ref{sec:reserve}) and
invariant under $\mathrm{Spin}(2n-2)$, hence Haar distributed. Induction
(with $1$ even mode deterministic) proves that $U$ has the exact law
$\prod_{j=1}^{n-1}B_j$ of independent $B_j\sim\mathrm{Beta}(j,j)$. Thus
for every integer $p\ge 1$,
\[
  \E U^p
  \ =\ \prod_{j=1}^{n-1}\prod_{i=0}^{p-1}\frac{j+i}{2j+i}
  \ =\ \prod_{j=1}^{n-1}\prod_{i=j}^{2j-1}\frac{i}{p+i}
  \ \le\ \left(\frac{2n}{p}\right)^{n(n-1)/2}.
\]
Since the roots $e_i-e_j$ cancel and the $e_i+e_j$ factors contribute
$(2n-i-j)/(2n-i-j+p)$ for $1\le i<j\le n$, grouping by $i$ gives the
same tail product, matching the inverse Weyl dimension of the $p$-th
Cartan power of the half-spin representation. For fixed $p$, factoring $2^{-p}$
per mode leaves $\E U^p\le N^{-p}(n+1)^{C_p}$; taking $p=\ceil{n^{3/2}}$
in Markov's inequality yields
$\Pr(U>cn^{-A})\le\exp(-\frac{1}{4}n^2\ln n+O(n^2)+O_{A,c}(n^{3/2}\ln n))
\le e^{-c_0 H}$. Splitting $Z_*$ at $n^{-4}$ (using $Z_*\le 1$ above and
fixed moments below) yields~\eqref{eq:stab-fg-tilt} for $\beta<c_0/2$.

\emph{$\SEP$/Schmidt.} For a fixed bounded-rank subspace in $\C^j$
against a Haar-rotated copy, a $1/4$-net on both unit spheres captures
half the operator norm in a scalar inner product, whose squared tail is
$(1-x)^{j-1}$, yielding $\Pr(W_j>x)\le C e^{-c j x}$ ($0\le x\le 1$)
with universal $c>0$. Because $V=V_A\otimes V_B$ is a product,
$Z_*=W_u W_v$ with independent factors; bounding $Z_*\le W_v$ inside the
exponential and integrating both tails proves~\eqref{eq:sep-tilt}. For a
fixed Schmidt-rank-$\chi$ query $\ket{\phi}$ whose enlarged $r$-plane
local supports have projections $E_A,E_B$, the compressed maximally
entangled core matrix has operator norm at most
$\sqrt{\widetilde{W}_u\widetilde{W}_v/r}$ while the query matrix has
trace norm at most $\sqrt{\chi}$, giving squared overlap at most
$(\chi/r)\widetilde{W}_u\widetilde{W}_v$.
\end{proof}

\subsection{Indistinguishability and uniform whole-hull separation}\label{sec:hull-sep}

\begin{proof}[Proof of the lower bounds in Theorem~\ref{thm:endpoint}]
\emph{Indistinguishability.}
In Lemma~\ref{lem:reserve}, choose $c>0$ small enough that $w R^2\le\beta H$
whenever $t\le c NH$ (for fixed $h$). Using
$\sum_{j>h}x^j/j!\le x^{h+1}e^x/(h+1)!$:
\begin{itemize}
  \item For $\STAB$ and $\FG$, take $h=2$; by~\eqref{eq:stab-fg-tilt},
        $D(\Omega_+,\Omega_-)\le O(N\operatorname{poly}(n)N^{-3/2})+o(1)=o(1)$.
  \item For $\SEP$/Schmidt with $u\ge v^\gamma$, fix $h$ so that
        $(h+1)/2>1+1/\gamma$ (e.g.\ $h=4$ when $u=v$); by
        \eqref{eq:sep-tilt}, $D(\Omega_+,\Omega_-)\le O(uv\,u^{-(h+1)/2})+o(1)=o(1)$.
  \item For general unbalanced $u\le v$, set $h=\ceil{10\log_2 N}$ so
        $R=O(\log^2 N)$, choose $t\le c NH/\log^4 N$ so $2wR^2\le\beta H$,
        and bound $\sum_{j>h}x^j/j!\le 2^{-h}e^{2x}$; then
        \eqref{eq:sep-tilt} with $p=0$ gives $D(\Omega_+,\Omega_-)=o(1)$.
\end{itemize}

\emph{Whole-hull separation.}
Take $0<\zeta<1/4$ so that $1-2\zeta>b$ in the trace problem or
$4\zeta<g$ in the fidelity problem. We construct a random effect
$0\preceq W\preceq I$ (depending on the latent minus draw)
satisfying, with probability $1-o(1)$,
\begin{equation}\label{eq:witness-sep}
  \Tr(W\rho)\ \ge\ 1-\zeta,
  \qquad
  \sup_{\sigma\in K}\Tr(W\sigma)\ \le\ \zeta.
\end{equation}
By data processing for the binary measurement $\{W,I-W\}$ (extending $W$
by zero on the odd sector for $\FG$), \eqref{eq:witness-sep} implies
$D_K(\rho)\ge 1-2\zeta>b$ in the trace problem, and
$F_K(\rho)\le(\sqrt{(1-\zeta)\zeta}+\sqrt{\zeta(1-\zeta)})^2\le 4\zeta<g$
in the fidelity problem.

Set $\eta<\zeta/20$ and $a_0=\zeta/4$. Let $S$ be the sum of the
uncorrected rank-$1$ signal projectors in the minus draw, and define the
contraction $W=S(S+a_0 I)^{-1}$ (which tolerates nonorthogonal signals).
With probability $1-o(1)$, the fallback is unused and at least
$(1-2\eta)M$ uncorrected signals occur by Hoeffding. For $s\ge 0$,
$s^2/(s+a_0)=s-a_0 s/(s+a_0)\ge s-a_0$. Summing over the positive
eigenvalues gives $\Tr(WS)\ge\Tr(S)-a_0\operatorname{rank}(S)\ge
\Tr(S)-a_0 M$, whence
\[
  \Tr(W\rho)\ \ge\ \lambda\Tr(WS)
  \ \ge\ (1-4\eta)(1-2\eta-a_0)\ >\ 1-\zeta.
\]

Now take an internal trace-distance net $\mathcal{N}$ of the free pure
rays at radius $\zeta/2$, of cardinality $|\mathcal{N}|\le\exp(C_\zeta H)$
(using Section~\ref{sec:coarse} for $\STAB$ and $\FG$, and a
constant-precision net of local Schmidt frames and coefficients of log
size $O_{\chi,\zeta}(u+v)$ for fixed Schmidt number $\chi$). Because
$0\preceq W\preceq I$ is a contraction, if $\bra{s}W\ket{s}\le\zeta/2$
for every $s\in\mathcal{N}$, then $\Tr(W\sigma)\le\zeta$ for all
$\sigma\in K$ by continuity and convexity. Since $W\preceq S/a_0$, it
suffices to bound $\bra{s}S\ket{s}\le a_0\zeta/2$ for all
$s\in\mathcal{N}$.

Choose $L>0$ with $La_0\zeta/2>C_\zeta+2$. For a fixed net point $s$,
let $X$ be its squared overlap with one random signal (zero on
correction draws). Choose the fixed core size sufficiently large that
\begin{equation}\label{eq:tilt-core}
  \E\big[e^{LHX}\big]\ \le\ 1+\frac{C_L H}{N}.
\end{equation}
For $\STAB$ and $\FG$, the projection argument in Section~\ref{sec:reserve}
gives $X\le\delta$; also $X\le\|V^*s\|^2$, a sum over the fixed core
basis, so a union bound at threshold $n^{-4}/\dim(\mathrm{core})$ in
Lemma~\ref{lem:orbits} gives $\Pr(X>n^{-4})\le e^{-c_0 H}$ (after
shrinking $c_0$ slightly). Taking $L\delta<c_0/2$ makes the upper tail
negligible, while on $X\le n^{-4}$ we have $LHX\le 1$ for large $n$
(since $LHn^{-4}=o(1)$), so $e^y\le 1+2y$ and $\E X\le 1/N$ control the
small part. For $\SEP$/Schmidt, using the tilded variables
$(\widetilde{W}_u,\widetilde{W}_v)$ of Lemma~\ref{lem:orbits}, taking
$L\chi/r<\beta$ and using $e^y-1\le ye^y$ with~\eqref{eq:sep-tilt}
($p=1$) establishes~\eqref{eq:tilt-core}. Finally pick $\kappa>0$ small
enough that $\kappa C_L<1$. By independence across the
$M=\floor{\kappa N}$ signals, exponential Markov, and a union bound over
$\mathcal{N}$,
\[
  \Pr\big(\exists s\in\mathcal{N}:\bra{s}S\ket{s}>a_0\zeta/2\big)
  \ \le\ \exp\big((C_\zeta - La_0\zeta/2 + \kappa C_L)H\big)
  \ \le\ e^{-H}\ =\ o(1).
\]
Thus a minus draw satisfies the far promise with probability $1-o(1)$,
while every plus draw lies in $K$. Any successful worst-case tester
would distinguish $\Omega_+$ from $\Omega_-$ with acceptance gap at
least $1/3-o(1)$, contradicting $D(\Omega_+,\Omega_-)=o(1)$.
\end{proof}

\section{Interior thresholds and one-mode bosonic obstruction}\label{sec:interior-boson}

\subsection{Interior thresholds}\label{sec:interior-proof}

\begin{proof}[Proof of Theorem~\ref{thm:interior}]
\emph{Upper bound.}
For the upper bound, assume that the input is supported on a known space
of dimension $N$. Applying O'Donnell--Wright quantum
tomography~\cite{ODonnellWright} with $O(N^2/\tau_0^2)$ copies yields
an estimate $\widehat\rho$ with $D(\rho,\widehat\rho)\le\tau_0$ with
probability $\ge 2/3$. Optimizing over the known hull $K_N$ (with
unbounded computation) changes $D_K$ by at most $\tau_0$ and $F_K$ by at
most $2\sqrt{2\tau_0}$ (via purifications and the triangle inequality),
giving $O(N^2)$ copies for any fixed gap.

\emph{Lower bound.}
Work inside the $N$-dimensional subspace $V_N$ where
$\tau=P_{V_N}/N\in K_N$. Choose $\varepsilon_0,\zeta>0$ so that
$\varepsilon_0<a$ in the trace problem (or $0<\varepsilon_0<1-\sqrt{f}$
in the fidelity problem) on the yes side and $1-2\zeta>b$ (or
$4\zeta<g$) on the no side. Apply Lemma~\ref{lem:cone-moment} in the
one-dimensional scalar cone $\R_+$ to
\[
  \mu_+\ =\ \delta_1,
  \qquad
  \mu_-\ =\ (1-1/B_0)\delta_0 + B_0^{-1}\delta_{B_0}.
\]
Embed $M=\kappa N$ independent draws using independent Haar unit
vectors in $V_N$ in~\eqref{eq:ensemble-def}, selecting in order: a
\emph{large} fixed integer $\kappa\ge(100/\varepsilon_0)^2$, then a
large fixed $B_0>16\kappa/\zeta$, then small fixed
$\eta<\min(\varepsilon_0/1200,\zeta/8,1/10)$, and finally
$h=\ceil{10\log_2 N}$ so $R=O(\log^2 N)$. Because a squared Haar overlap
$Z_*$ has beta tail $\Pr(Z_*>x)=(1-x)^{N-1}$,
$\E e^{\beta N(Z_*+1/N)}=O(1)$ for small absolute $\beta>0$ (for
example $\beta=1/4$ and $N\ge 2$). Exactly as in
Section~\ref{sec:hull-sep}, Lemma~\ref{lem:reserve} yields
$D(\Omega_+,\Omega_-)=o(1)$ at $t\le c N^2/\log^4 N$.

On the plus side, compare $\rho$ to the unweighted empirical mean of the
$M$ Haar projectors $P_i$: its expected squared Hilbert--Schmidt
distance to $\tau$ is $(1-1/N)/M$, so its expected trace distance to
$\tau$ is at most $\sqrt{N/M}/2$. Writing the centered sum as the
unweighted centered mean times $1-4\eta$ plus a residual of trace
distance at most $(1-4\eta)\sum_{i=1}^M |X_i-1|/M$, using
$\E|X_+-1|\le\eta+m\le 2\eta$ and that fallback sets the distance to
zero, we obtain
\[
  \E D(\rho,\tau)
  \ \le\ \frac{1}{2}\sqrt{\frac{N}{M}} + \E|X_+-1|
  \ \le\ \frac{1}{2\sqrt{\kappa}} + 2\eta.
\]
Our choice of $\kappa$ and $\eta$ ensures
$D_K(\rho)\le D(\rho,\tau)\le\varepsilon_0$ (hence
$F_K(\rho)\ge(1-\varepsilon_0)^2>f$) except with probability at most
$1/100$ by Markov's inequality.

On the minus side, the uncorrected spikes (each of weight $B_0$ and
probability $1/(B_0(1+m))$) have expected weighted trace
$(1-4\eta)/(1+m)\ge 1-5\eta$. By concentration at fixed $B_0$, with
probability $1-o(1)$ the fallback is unused, the spike trace
contribution is at least $1-7\eta>1-\zeta$, and their count is at most
$2M/B_0\le\zeta N/8$. Let $W$ be the orthogonal projector onto the span
of these spikes, which is Haar distributed conditional on its rank
$r_{\mathrm{sp}}\le\zeta N/8$. For any fixed unit vector $u$,
$\bra{u}W\ket{u}$ has the law $A/T$ where $T$ is a sum of $N$
independent mean-$1$ exponentials and $A$ is a partial sum of at most
$\zeta N/8$ of them. The event $A/T>\zeta/2$ implies either $T<N/2$
(probability $\le(e^{1/2}/2)^N$) or $A>\zeta N/4$ (probability
$\le\exp(-(1-\ln 2)\zeta N/8)$), so $\Pr(\bra{u}W\ket{u}>\zeta/2)\le
e^{-c_\zeta N}$ (also for vectors of norm $\le 1$). Union bounding over
the assumed $\exp(o(N))$ net at vector radius $\zeta/8$ (since quadratic
forms are $2$-Lipschitz on the unit ball) yields~\eqref{eq:witness-sep}
with probability $1-o(1)$. For the rectangular Schmidt hull at this
fixed radius, a net of log size at most $C_{\chi,\zeta}(u+v)$ suffices;
since $(u+v)/(uv)\le 2/u$, choosing $u>4C_{\chi,\zeta}/c_\zeta$ makes
the union bound at most $\exp(-c_\zeta uv/2)$. Since $1/100+o(1)$ leaves
a constant acceptance gap, any tester requires $\Omega(N^2/\log^4 N)$
copies.
\end{proof}

\subsection{One bosonic mode without an energy cutoff}\label{sec:boson}

Work on one bosonic mode in the Bargmann representation with orthonormal
Fock basis $z^j/\sqrt{j!}$ ($j\ge 0$). Every normalized pure Gaussian
state has Bargmann function $s(z)=c\exp(\alpha z^2/2+\beta z)$ with
$|\alpha|<1$ and $\beta\in\C$. Let $P_N$ be the projection onto
occupations $\{0,\dots,N-1\}$, and let $C_N=P_N a^\dagger P_N$ denote
the compressed creation operator on the $N$-dimensional head (shifting
$\ket{j}\mapsto\sqrt{j+1}\ket{j+1}$ for $0\le j\le N-2$ and annihilating
$\ket{N-1}$).

\begin{lemma}[Polynomial covering number of compressed one-mode Gaussians]\label{lem:boson-net}
For every fixed radius $\delta>0$, the compressed set
$\{P_N\ket{s} : \ket{s}\text{ pure Gaussian}\}$ admits a vector-norm
$\delta$-net in the unit ball of size $\operatorname{poly}_\delta(N)$.
\end{lemma}

\begin{proof}
Every normalized Bargmann function satisfies $|s(z)|\le e^{|z|^2/2}$ by
Cauchy--Schwarz. If $|\beta|\ge 8N$, pick $z=\bar\beta/2$ so that
$|z|=|\beta|/2$ and $\beta z=|\beta|^2/2$; then
$\Re(\alpha z^2/2+\beta z)\ge -|\beta|^2/8+|\beta|^2/2=3|\beta|^2/8$, so
$|c|\le e^{-|\beta|^2/4}$ uniformly as $|\alpha|\uparrow 1$. By Cauchy's
coefficient estimate on the unit circle, every retained coefficient
$j<N$ obeys $|c_j|\le\sqrt{N!}\exp(-|\beta|^2/4+|\beta|+1/2)$, so
$\|P_N s\|\le\sqrt{N\,N!}\exp(-|\beta|^2/4+|\beta|+1/2)\le\delta/4$
uniformly for large $N$ (including $0$ as a net center and enlarging the
constant for finitely many small $N$).

On the bounded convex product of disks $\{|\alpha|<1,\,|\beta|<8N\}$,
set $w(\alpha,\beta)=P_N\exp(\alpha z^2/2+\beta z)$. Since $w_0=1$, we
have $\|w\|\ge 1$ all the way to the formal boundary $|\alpha|=1$.
Differentiating the power series term by term yields
$\partial_\beta w=C_N w$ and $\partial_\alpha w=\frac{1}{2}C_N^2 w$,
where $P_N(a^\dagger)^2 P_N=C_N^2$ satisfies $\|C_N\|_\op=\sqrt{N-1}$
and $\|C_N^2\|_\op=\sqrt{(N-1)(N-2)}$ for $N\ge 2$ (both vanish at
$N=1$; note that retaining the left projection $P_N$ in $C_N$ is
essential, as the uncompressed $(a^\dagger)^2\ket{N-1}$ has norm
$\sqrt{N(N+1)}>N$). Because the real differential of normalization
$w\mapsto w/\|w\|$ is the orthogonal tangent projection divided by
$\|w\|$ (of norm at most $1$ here), the normalized head vector $w/\|w\|$
has global Lipschitz constant $O(N)$ along segments in the convex
parameter disks. Gridding $\alpha$ and $\beta$ at step $c\delta/N$ and
the scalar $c\|w\|$ (which lies in the unit disk since $\|P_N s\|\le 1$)
at step $c\delta$ produces a $\delta$-net in the unit ball of size
$O_\delta(N^6)=\operatorname{poly}_\delta(N)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:endpoint}(4) and the bosonic case of Theorem~\ref{thm:interior}]
Let $\sigma_N$ be the uniform mixture of coherent-state projectors
$\ket{z}\bra{z}$ over the disk $|z|^2\le R_0=(1+\theta)N$ ($0<\theta<1$).
By continuity on compact disks, $\sigma_N$ belongs to the trace-norm
closed bosonic Gaussian hull $K$. In the Fock basis, $\sigma_N$ is
diagonal with weights $p_j=R_0^{-1}\int_0^{R_0}(e^{-x}x^j/j!)\,dx$.
For every $j<N$, the incomplete gamma integral is the CDF of a sum of
$j+1\le N$ unit exponentials at $(1+\theta)N$, hence at least
$1-e^{-c_\theta N}$. For any fixed $0<\eta'<1$, taking
$0<\theta<\min(1,\eta'/2)$ gives $(1-e^{-c_\theta N})/(1+\theta)\ge
1-\eta'$ for all large $N$, hence
\begin{equation}\label{eq:boson-channel}
  \sigma_N\ =\ (1-\eta')\frac{P_N}{N} + \eta'\omega_N
\end{equation}
for a density operator $\omega_N$, inducing the CPTP channel
$\Phi_N(X)=(1-\eta')X+\eta'\Tr(X)\omega_N$ on head states (with mean
photon number $O(N)$ since $\eta'\Tr(\hat n\omega_N)\le R_0/2$).

For any fixed endpoint promise, fix $0<\alpha\le\min(1/8,\zeta/8)$ and
take $N\ge 2/\alpha$ so that $k=\floor{\alpha N}\ge\alpha N/2$. Let $Q$
be a Haar random rank-$k$ projector inside the head $P_N\cH$. Comparing
$\tau=P_N/N$ with the mixture $\Omega=\E[(Q/k)^{\otimes t}]$,
Hilbert--Schmidt Cauchy--Schwarz gives
$D(\tau^{\otimes t},\Omega)^2\le\frac{1}{4}(\E[(N\Tr(QQ')/k^2)^t]-1)$
for independent $Q'$. Fix $Q$, reveal the $k$ orthonormal columns of
$Q'$ sequentially, and let $S_i$ be their cumulative mass against $Q$.
The Doob martingale for $S_k$ is $S_i+(k-i)(k-S_i)/(N-i)$, whose $i$-th
increment is $(N-k)/(N-i)\le 1$ times a centered variable bounded by $1$
with conditional variance at most $1/(N-i+2)$ (by the Haar second moment
in dimension $N-i+1$). Using $e^x\le 1+x+x^2$ for $|x|\le 1$ iteratively
yields $\E e^{u(S_k-k^2/N)}\le e^{u^2 k/(N-k)}$ for $0\le u\le 1$.
Applying $1+x\le e^x$ with $u=tN/k^2\le 4c_\alpha/\alpha^2$ and setting
$c_\alpha=\alpha^2/16$ makes $D(\tau^{\otimes t},\Omega)<1/5$ for all
$t\le c_\alpha N$.

Now take $0<\eta'\le\zeta/2$ and apply the common channel
$\Phi_N^{\otimes t}$ to both ensembles. For the endpoint problem, on the
null side $\Phi_N(\tau)=\sigma_N\in K$ is \emph{exactly free}, while on
the alternative side the output $\Phi_N(Q/k)$ has $Q$-mass at least
$1-\eta'\ge 1-\zeta$ and Lemma~\ref{lem:boson-net} with the Haar
projection tail of Section~\ref{sec:interior-proof} bounds
$\sup_{\sigma\in K}\Tr(Q\sigma)\le\zeta$ except on an event of
probability $o(1)$. The induced binary comparison gives the promised
distance or fidelity gap, while data processing keeps the tensor-power
ensemble distance below $1/5$, contradicting the required $1/3-o(1)$ gap
and forcing $\Omega(N)$ copies. For the interior problem, run the scalar
construction of Section~\ref{sec:interior-proof} on the head with
reference $\tau=P_N/N$, making the spike mass at least $1-\zeta/2$ and
the rank at most $\zeta N/8$, and apply $\Phi_N$ to every copy. The plus
state is within $\varepsilon_0$ of the free state $\Phi_N(\tau)$ by
contractivity except on the stated small exceptional set, while the
minus state has spike-span mass at least $(1-\eta')(1-\zeta/2)\ge
1-\zeta$; Lemma~\ref{lem:boson-net} and the projection tail bound every
free comparator by $\zeta$ on that span, and contractivity preserves
indistinguishability, forcing $\Omega(N^2/\log^4 N)$ copies. Since $N$
is arbitrary, no finite uniform copy bound exists for one mode. For more
modes, tensor the inputs with vacuum and the witness with the extra
vacuum projector: vacuum contraction of a pure multimode Gaussian gives
zero or a subnormalized one-mode Gaussian of norm at most $1$ (by
setting the extra Bargmann variables to zero), and the bound passes to
mixtures and trace closure.
\end{proof}

\begin{remark}[Scope of the obstruction]\label{rem:scope}
Because $K$ contains a faithful state on the working support (such as a
thermal state even in infinite dimension), no finite-copy POVM can
achieve perfect completeness with nontrivial soundness on that support.
The symmetric-subspace projection on two copies of a mixed state has
probability $(1+\Tr\rho^2)/2$, and convexity alone determines neither
hardness nor easiness: for instance, the full state space on a known
subspace $L$ has hull fidelity $\Tr(P_L\rho)$, testable in
$O((f-g)^{-2})$ copies with no rank bound. For a known $r$-dimensional
input support, tomography to infidelity at most $\Delta^2/100$ takes
$O(r^2/\Delta^2)$ copies at constant failure
probability~\cite[Theorem~1.3]{PSTW}: trace distance is at most
$\Delta/10$ and aligned purifications differ in norm by at most
$\sqrt{2}\,\Delta/10$, so optimizing either score over the full
comparator set preserves the gap even when the closest free state lies
outside that support.
\end{remark}

\section{Full-range positive fidelity compiler}\label{sec:pos-fid}

We now prove Theorem~\ref{thm:pos-fid} in an arbitrary separable Hilbert
space $\cH$.

\subsection{Frame reduction and common random purification}\label{sec:frame-pur}

Suppose $\operatorname{rank}(\rho)\le r$ ($r\ge 1$) and fix a
purification $\ket{v}=\sum_{j=1}^r\ket{v_j}\otimes\ket{j}\in\cH\otimes\C^r$
(so $\rho=VV^*$ for column map $V\colon\C^r\to\cH$). Extend
$h(w)=\sup_{s\in S}|\braket{w}{s}|^2$ homogeneously of degree~$2$ with
$h(0)=0$. For any integer $k\ge 1$, the fidelity to mixtures of at most
$k$ rays in $S$ satisfies the convex-roof identity (cf.~\cite{SKB})
\begin{equation}\label{eq:frame-id}
  F_{K_k}(\rho)
  \ =\ \sup_{A\in\C^{k\times r},\,A^*A\preceq I}
       \sum_{i=1}^k h\Big(\sum_{j=1}^r A_{ij}\ket{v_j}\Big).
\end{equation}
Indeed, for $\sigma=\sum_{i=1}^k p_i\ket{s_i}\bra{s_i}=WW^*$ with
$W=[\sqrt{p_i}\ket{s_i}]$, polar decomposition gives
$\sqrt{F(\rho,\sigma)}=\|W^*V\|_1=\sup_{A^*A\preceq I}\Re\Tr(A^*W^*V)$.
Relabel $\bar A$ as $A$ (which preserves the contraction ball), absorb
phases into the rows of $A$, maximize over $\sqrt{p_i}$ by
Cauchy--Schwarz, square, and optimize the rays $s_i\in S$ independently
to obtain~\eqref{eq:frame-id} (including when $k<r$). For the
unrestricted closed convex hull $K$, we may set $k=r^2$: completing any
finite frame $A$ by adding rows from $(I-A^*A)^{1/2}$ cannot decrease
the sum, and maximizing the linear objective over squared row lengths at
fixed row directions over the $r^2$-dimensional Hermitian identity
constraint attains its maximum at a vertex with at most $r^2$ nonzero
rows; continuity of fidelity extends the supremum to the trace closure.

\begin{lemma}[Eliminating the common purification reference]\label{lem:pur-elim}
For every $t,r\ge 1$, there is a map $E\mapsto\widetilde{E}$ from POVM
effects $E$ on $(\cH\otimes\C^r)^{\otimes t}$ to POVM effects
$\widetilde{E}$ on $\cH^{\otimes t}$, independent of $\rho$, such that
for every normal state $\rho$ on $\cH$ of rank at most $r$ and every
purification $\ket{v}\in\cH\otimes\C^r$ of $\rho$,
$\Tr(\widetilde{E}\rho^{\otimes t})=\int_{U(r)}\bra{v}^{\otimes t}
(I\otimes U^{\otimes t})^* E (I\otimes U^{\otimes t})\ket{v}^{\otimes t}\,dU$.
\end{lemma}

\begin{proof}
Decompose $\cH^{\otimes t}=\bigoplus_\lambda H_\lambda\otimes[\lambda]$
and $(\C^r)^{\otimes t}=\bigoplus_\lambda E_\lambda\otimes[\lambda]$
under the finite symmetric group $S_t$ (the system multiplicities
$H_\lambda$ may be infinite-dimensional, while each $E_\lambda$ is a
finite-dimensional irreducible $U(r)$-module). The diagonal $S_t$
invariants are the image of the isometry
$J\colon\bigoplus_{\lambda:E_\lambda\ne 0}H_\lambda\otimes E_\lambda
\to(\cH\otimes\C^r)^{\otimes t}$ that appends the normalized invariant
vector $d_\lambda^{-1/2}\sum_{i=1}^{d_\lambda}\ket{i,i}$ on the two real
Specht factors, where $d_\lambda=\dim[\lambda]$. Write
$\ket{v}^{\otimes t}=J\bigoplus_\lambda\psi_\lambda$. Compress $E$ to
$J^* E J$ and twirl the reference by simultaneous $U(r)$-rotations; by
Schur's lemma the result is $\bigoplus_\lambda B_\lambda\otimes
I_{E_\lambda}$ with $0\preceq B_\lambda\preceq I$ on $H_\lambda$.
Tracing out the reference in the vector state gives
$\rho^{\otimes t}=\bigoplus_\lambda\Tr_{E_\lambda}|\psi_\lambda\rangle
\langle\psi_\lambda|\otimes I_{[\lambda]}/d_\lambda$. Therefore
$\widetilde{E}=\bigoplus_\lambda B_\lambda\otimes I_{[\lambda]}$,
extended by zero on absent reference types, has the required expectation
(cf.~\cite{TWZ,WW}).
\end{proof}

\subsection{Frame net, quantum OR, and spectral swap filter}\label{sec:fid-proof}

\begin{proof}[Proof of Theorem~\ref{thm:pos-fid}]
\emph{Part~1 and rank-bounded Part~2.}
Set $k=r^2$ for Part~1 (or the given $k$ for rank-bounded Part~2).
Given copies of a common purification $\ket{v}$, fix a contraction
$A\in\C^{k\times r}$ ($A^*A\preceq I$). Measuring the reference with the
sub-POVM $\{A_i^*A_i\}_{i=1}^k$ (completed by a failure outcome) yields
row outcome $i$ with probability $p_i=\|\sum_j A_{ij}\ket{v_j}\|^2$,
leaving the normalized conditional pure system state
$\ket{u_i}=p_i^{-1/2}\sum_j A_{ij}\ket{v_j}$ whenever $p_i>0$. To
estimate the objective $\sum_{i=1}^k p_i h(\ket{u_i})$ to within
$\Delta/16$: estimate all $p_i$ to accuracy $\delta=\Delta/(128k)$ via
Hoeffding with joint failure probability at most $1/40$; drop rows
estimated below $2\delta$ (on that event's complement, retained rows
have $p_i\ge\delta$ and dropped mass is at most $3k\delta$); on a fresh
batch of $O((m+\ln(100k))/\delta)$ trials collect $m$ conditional copies
of each retained row (with Chernoff failure at most $1/40$); and on each
retained row put $J=\ceil{64/\Delta}$ and $d=1/J$, run the assumed
pure-ray pilot on $(f_j,g_j)=(jd,(j-1)d)$ for $2\le j\le J$, and return
the largest accepted $f_j$ (with default $0$). Simultaneous correctness
of all promised decisions puts this estimate within $2d$ of $h$,
regardless of the other decisions. Amplifying by majority voting makes
the probability of any promised error over all retained rows at most
$1/40$, so the total additive error is at most
$3k\delta+k\delta+2d\le\Delta/16$ (using the true $p_i$ for the
row-score error) with failure probability at most $3/40$ and a polynomial
copy budget.

Because $|h(w)-h(z)|\le(\|w\|+\|z\|)\|w-z\|$, the objective in
\eqref{eq:frame-id} is $2$-Lipschitz in operator norm on contractions
$A$. Take a $\Delta/32$-net of the contraction ball in $\C^{k\times r}$
of cardinality $L\le(1+64/\Delta)^{2kr}$. Amplify each net candidate's
midpoint test on a common copy budget (costing factor $O(\ln(2L))$) to
reduce the rejection error to $1/(1000L)$ for candidates of score at
least $f-\Delta/16$, and the acceptance error to that level for scores
at most $g$, obtaining effects $B_1,\dots,B_L$. Form the quantum OR
aggregation (cf.~\cite{HLM})
\[
  B\ =\ \sum_{i=1}^L B_i,
  \qquad
  A_{\mathrm{yes}}\ =\ B(B+I/10)^{-1}.
\]
By operator monotonicity of $x\mapsto x/(x+1/10)$ (via inverse order),
$A_{\mathrm{yes}}\succeq B_i/(1+1/10)=(10/11)B_i$ for every $i$, even
for noncommuting $B_i$, while $A_{\mathrm{yes}}\preceq 10B$. Thus
$A_{\mathrm{yes}}$ accepts with probability $\ge (10/11)(1-1/(1000L))$
on yes inputs and at most $1/100$ on no inputs. Removing the reference
via Lemma~\ref{lem:pur-elim} proves Part~1 (and rank-bounded Part~2).

\emph{Part~2 (arbitrary input rank, comparator cap $k$).}
Put $s=(\Delta/64)^2/k$. For any cutoff $q\in[s,2s]$, let $P=1_{[q,1]}(\rho)$
(closed retained interval), $\rho_0=P\rho P$, and $p=\Tr\rho_0$. For any
rank-$\le k$ comparator $\sigma$, $\|(\sqrt{\rho}-\sqrt{\rho_0})\sqrt{\sigma}\|_2
\le\sqrt{2s}$ gives
\[
  0\ \le\ \sqrt{F(\rho,\sigma)}-\|\sqrt{\rho_0}\sqrt{\sigma}\|_1
   \ \le\ \sqrt{k}\|(\sqrt{\rho}-\sqrt{\rho_0})\sqrt{\sigma}\|_2
   \ \le\ \sqrt{2ks},
\]
so $F_{K_k}(\rho)$ differs from $p\,F_{K_k}(\rho_0/p)$ (interpreted as
$0$ at $p=0$) by at most $2\sqrt{2ks}<\Delta/16$, while
$\operatorname{rank}(\rho_0)\le 1/s$. With an ideal spectral filter
outputting flagged copies of $\rho_0$, estimate $p$ to error $\Delta/32$
(returning $0$ if estimated below $\Delta/16$; otherwise $p\ge\Delta/32$)
and run the rank-bounded tester above on normalized retained copies
using the same grid convention (clipping estimated scores to $[0,1]$) to
estimate $F_{K_k}(\rho_0/p)$ to error $\Delta/8$, requiring a fixed
polynomial budget $B_0$ of filter trials with error $<1/10$ uniformly
in $q$.

To realize the filter from copies alone with no spectral-gap assumption,
draw a single common cutoff $q$ uniformly from $[s,2s]$ for the whole
batch and set $w=s^2/1000$. Since $\rho$ has at most $2/s$ eigenvalues
above $s/2$, the probability that any eigenvalue falls within $w$ of $q$
is at most $4w/s^2=1/250$. On each target copy plus $l$ fresh program
copies, jointly measure the threshold projection at $q$ of the average
swap observable
\begin{equation}\label{eq:Jl-def}
  J_l\ =\ \frac{1}{l}\sum_{j=1}^l \SWAP_{0j}.
\end{equation}
On a target eigenvector $\ket{u}$ with eigenvalue $x$, distinct ordered
swaps contract to $\bra{u}\rho^2\ket{u}=x^2$ while equal swaps square to
$I$, so $J_l$ has mean $x$ and variance $(1-x^2)/l$. On a good cutoff
($|x-q|\ge w$), Chebyshev bounds the wrong-flag probability by
$1/(lw^2)$. Coherently writing the spectral decision flag onto a
purification of the $l$ program copies differs from appending the ideal
flag to the unchanged state only on the wrong spectral subspace, with
squared Euclidean norm twice the wrong-flag probability; dephasing flags
and tracing out the program shows that the actual flagged state lies
within trace distance $\sqrt{2/l}/w$ of the ideal flagged output. Taking
$l=\ceil{20000 B_0^2/w^2}$ makes the $B_0$-trial tensor error at most
$1/100$ conditionally on the common good cutoff, completing Part~2.
\end{proof}

\section{Full-range positive trace-distance regimes}\label{sec:pos-trace}

We now prove Theorem~\ref{thm:pos-trace} using coherent vertical
compression, local spectral filtering, and empirical comparator lists.

\subsection{Coherent vertical compression}\label{sec:vertical}

Let $\rho=VV^*$ with column map $V\colon\C^r\to\cH$ of a common
purification $\ket{v}$, and let $P$ be a finite-rank orthogonal
projection such that all candidate comparators are supported on $P\cH$.
Split $V_1=PV$ and $V_2=(I-P)V$, and let $G=V_2^*V_2\in\C^{r\times r}$.
By polar decomposition $V_2=U\sqrt{G}$ with partial isometry
$U\colon\supp(G)\subseteq\C^r\to\operatorname{ran}(V_2)\subseteq P^\perp\cH$,
replacing $V$ by the \emph{vertical} concatenation
\begin{equation}\label{eq:vert-comp}
  V_{\mathrm{comp}}\ =\ V_1\oplus\sqrt{G}\ \colon\ \C^r\to P\cH\oplus\C^r
\end{equation}
preserves the exact nonzero spectrum of $\rho-\sigma$ (hence
$D(\rho,\sigma)$ identically) for every comparator $\sigma$ supported on
$P\cH$. Preserving the off-diagonal coherence block $V_1\sqrt{G}$ is
essential: dephasing $P\cH$ from $(I-P)\cH$ strictly lowers the trace
distance in general (verified in Section~\ref{sec:verify}).

Given copies of $\ket{v}$, applying the two-outcome projection $\{P,I-P\}$
on the system --- keeping the full state on success and tracing the system
to keep only the reference on failure --- outputs the direct sum of the
subnormalized pure projector $\ket{\mathrm{vec}(V_1)}\bra{\mathrm{vec}(V_1)}$
and the failure reference marginal $G^{\mathsf{T}}$ in total dimension
$r\operatorname{rank}(P)+r$. Apply standard tomography~\cite{ODonnellWright}
with initial trace-norm error at most $e/2$ in
$\operatorname{poly}(r,\operatorname{rank}(P),1/e)$ copies, and fit a
nearest pair $(\hat x,\widehat G)$ with $\widehat G\succeq 0$ and
$\|\hat x\|^2+\Tr\widehat G=1$ to the two-block output (using finite
nets with arbitrarily small slack and a deterministic tie rule for
measurability). Writing $x=\mathrm{vec}(V_1)$, the fitted error obeys
\[
  \|xx^*-\hat x\hat x^*\|_1 + \|G-\widehat G\|_1\ \le\ e.
\]
For $a=\|x\|^2+\|\hat x\|^2$ and $b=2|\braket{x}{\hat x}|$, the squared
vector discrepancy after global phase alignment (which acts as a scalar
unitary on $P\cH$ leaving all head-supported comparators invariant) is
$a-b\le\sqrt{a^2-b^2}=\|xx^*-\hat x\hat x^*\|_1$. Moreover, the
Powers--St\o rmer inequality $\|A-B\|_2^2\le\|A^2-B^2\|_1$ for positive
$A=\sqrt{G},B=\sqrt{\widehat G}$ (diagonal entries of $A^2-B^2$ in an
eigenbasis of $A-B$ equal $(A-B)_{ii}(A+B)_{ii}$ with
$(A+B)_{ii}\ge|(A-B)_{ii}|$) yields
$\|\sqrt{G}-\sqrt{\widehat G}\|_2^2\le\|G-\widehat G\|_1$. Thus the
stacked purifications differ in Euclidean norm by at most $\sqrt{e}$
after phase alignment, and the reconstructed distance to every
head-supported comparator differs from $D(\rho,\sigma)$ by at most
$\sqrt{e}$.

\subsection{Rank and comparator caps}\label{sec:trace-proof}

\begin{proof}[Proof of Theorem~\ref{thm:pos-trace}]
\emph{Part~1: rank-bounded $\SEP$ and fixed Schmidt number $\chi$.}
Set $d_0=\Delta/100$, $s=d_0^2/r$, and $t=d_0^2 s/(8\chi)$. For cutoffs
$q_A,q_B\in[t,2t]$, let $P_A=1_{[q_A,1]}(\rho_A)$, $P_B=1_{[q_B,1]}(\rho_B)$
(closed intervals, each of rank at most $m=\ceil{1/t}$), and
$P=P_A\otimes P_B$. Split $V_1=PV$ and $V_2=(I-P)V$. For $\|z\|=1$,
$Vzz^*V^*\preceq\rho$, so its reduced operators are dominated by
$\rho_A,\rho_B$ respectively. Identifying $Vz$ with its coefficient
matrix $M_z\colon\overline{\cH_B}\to\cH_A$, we have
$\|(I-P_A)M_z\|_\op\le\sqrt{2t}$ and $\|M_z(I-\bar P_B)\|_\op\le\sqrt{2t}$.
The matrix of $V_2 z$ is $(I-P_A)M_z + P_A M_z(I-\bar P_B)$, whose
operator norm (largest Schmidt amplitude) is at most $2\sqrt{2t}$.

In the analysis only, discard singular values of $V_2$ below $\sqrt{s}$,
letting $L\subseteq P^\perp$ be the retained range and
$V'=V_1+\Pi_L V_2$. Then $\|VV^*-V'V'^*\|_1\le 2\sqrt{rs}=2d_0$. Every
unit vector in $L$ has the form $V_2 z$ with $\|z\|\le s^{-1/2}$, so
every unit Schmidt-rank-$\chi$ ray has projection onto $L$ of norm at
most $\sqrt{8\chi t/s}=d_0$. Setting $R=P+\Pi_L$ gives
$\|R\sigma R-P\sigma P\|_1\le 2d_0$ for every $\sigma\in K$ (by convexity
and closure). Writing $\Phi(\rho,\sigma)=\Tr(\rho-\sigma)_+$ (equal to
$D(\rho,\sigma)$ for normalized states), restricting the optimizing
effect to $R$ gives
\[
  \Phi(\rho,\sigma)
  \ \ge\ \Phi(V'V'^*,P\sigma P)-4d_0
  \ \ge\ \Phi(\rho,\sigma_P)-6d_0,
\]
where $\sigma_P=P\sigma P/\Tr(P\sigma P)\in K$ (picking any allowed state
on $P$ if $\Tr(P\sigma P)=0$; if $P=0$, the first inequality directly
gives $\Phi(\rho,\sigma)\ge 1-6d_0$). Since $P$ is local, compression
preserves Schmidt number and any comparator term cap; padding both local
subspaces to fixed dimension $m=\ceil{1/t}$ cannot improve the optimum
(compressing a padded comparator onto the original product head leaves
the auxiliary tail untouched and cannot increase $\Phi$, while every
original head comparator embeds into the padded head).

Let $B_{\mathrm{tom}}$ denote the fixed number of independent two-block
data used for tomography with trace-norm error $e/2$ and failure
probability at most $1/20$, in dimension $rm^2+r$. First work with ideal
filters and copies of the same purification. Keep both local tests
coherent through the flag computation; on joint success keep the system
and reference, and otherwise discard the system and keep only the
reference. Tracing the system on failure erases the cross terms between
the three orthogonal failure outcomes, so retaining only the logical AND
implements exactly the required two-block channel. Condition on a
success pattern with $d$ successes, reorder the successful local
systems, and regard every reference and the classical pattern as
auxiliary. Compress the conceptual decision effect to this pattern and
average it over the same $U_A,U_B\in U(m)$ on all successful slots on
the respective sides. The score is invariant under those local changes
of coordinates and the tomography guarantee is uniform, so the average
preserves that guarantee. Schur--Weyl duality expresses the averaged
effect on types $\lambda,\mu\vdash d$ as
$I_{H_{\lambda,m}}\otimes I_{H_{\mu,m}}\otimes E_{\lambda\mu}$, where
$0\preceq E_{\lambda\mu}\preceq I$ acts on the two Specht modules and
auxiliary registers (cf.~\cite[Theorem~1.1]{LoweTan} in finite
dimension). On the original local spaces, decompose under the two
permutation groups and use those same $E_{\lambda\mu}$ tensored with
identity on their multiplicities, setting zero on types absent at
dimension $m$ (with the empty pattern using just the auxiliary effect).
This defines a basis-independent effect on all inputs, even when a local
dimension is infinite or below $m$: an isometric inclusion of either
true local head intertwines all slot permutations, hence acts on the
multiplicity spaces and as identity on Specht factors, so its
compression reproduces the exact probabilities of any embedding of the
true head into $\C^m$.

Now draw common independent cutoffs $q_A,q_B\in[t,2t]$ per batch, set
$w=t^2/1000$, and take $\ell\ge 20000 B_{\mathrm{tom}}^2/w^2$ fresh
local program systems per side per trial (obtained from independent
copies by discarding unused registers). The probability of either bad
cutoff is at most $2/250$. Expanding a purification of a target marginal
in its Schmidt basis against everything else, orthogonality of the
opposing factors sums squared vector errors with the corresponding
eigenvalue weights, so substituting one coherent filter costs at most
$\sqrt{2/\ell}/w$ in trace distance. Applying the two substitutions
successively while retaining all branches preserves the other marginal
before conditioning on outcomes, keeping total batch simulation error at
most $2/100$. The experiment uses at most $B_{\mathrm{tom}}(1+2\ell)$
purified copies. Apply Lemma~\ref{lem:pur-elim} to the entire resulting
effect, including the programs and random cutoffs. Taking $e\le d_0^2$
makes the score error $6d_0+\sqrt{e}=7\Delta/100<\Delta/2$, and total
failure probability is at most $1/20+2/250+2/100<1/3$, proving the
rank-bounded bound of Part~1.

\emph{Part~2: rank-bounded $\STAB$ and $\FG$.}
Since $\operatorname{rank}(\rho)\le r$, the positive spectral subspace of
$\rho-\sigma$ has dimension at most $r$, so $|\Phi(\rho,\sigma_1)-
\Phi(\rho,\sigma_2)|\le\sqrt{r}\|\sigma_1-\sigma_2\|_2$. Sampling an
empirical average of $m=\ceil{4096 r/\Delta^2}$ pure rays from any
convex decomposition of $\sigma\in K$ incurs expected squared
Hilbert--Schmidt error at most $1/m$, so there exists an $m$-term
empirical average within $\Delta/64$ in score; rounding each ray to a
trace-distance $\Delta/64$-net $\mathcal{N}$ (of log size $O(n^2)$ for
$\STAB$ and $O(n^2\ln((n+1)/\Delta))$ for $\FG$) loses at most another
$\Delta/64$. For each net-list candidate (a list of $m$ rays, at most
$|\mathcal{N}|^m$ candidates; under a term cap $k$, draw from the
at-most-$k$ decomposition and round identical atoms identically so the
list has at most $k$ distinct rays), its support $P$ is \emph{known} of
rank at most $m$. Estimate its trace distance to within $\Delta/8$ via
Section~\ref{sec:vertical}, amplify each candidate using the one-sided
convention of Section~\ref{sec:fid-proof} (with good candidates at
distance at most $a+\Delta/32$ and bad candidates at least $b$),
aggregate the midpoint tests by the quantum OR operator
$B(B+I/10)^{-1}$ (paying factor
$O(1+m\ln|\mathcal{N}|)=\operatorname{poly}(n,r,1/\Delta)$), and remove
the reference via Lemma~\ref{lem:pur-elim}.

\emph{Arbitrary-rank inputs with comparator term cap $k$.}
Apply the global swap spectral filter of Section~\ref{sec:fid-proof} to
$\rho$ with uniform cutoff $q\in[s',2s']$ where $s'=\Delta/(128k)$,
obtaining $\rho_0=1_{[q,1]}(\rho)\rho$ of trace $p$ and rank at most
$1/s'$. Replacing failure outputs by a known orthogonal flag state
$\ket{\perp}\bra{\perp}$ (realized in the bipartite case as a product of
two new orthogonal local flags $\ket{\perp_A}\otimes\ket{\perp_B}$)
produces the flagged state
$\rho_{\mathrm{flag}}=\rho_0\oplus(1-p)\ket{\perp}\bra{\perp}$ of rank
at most $\ceil{1/s'}+1$. For every rank-$\le k$ comparator $\sigma$
(supported on the original space, orthogonal to $\ket{\perp}$), the
positive spectral projector of $\sigma-\rho_0$ has rank at most $k$,
giving
\[
  0\ \le\ D(\rho_{\mathrm{flag}},\sigma) - D(\rho,\sigma)
   \ =\ \Tr(\sigma-\rho_0)_+ - \Tr(\sigma-\rho)_+
   \ \le\ 2ks'\ =\ \frac{\Delta}{64}.
\]
Test with $a'=a+\Delta/64$, $b'=b$, $\Delta'=63\Delta/64$, and rank
budget $\ceil{1/s'}+1$, keeping the comparator set strictly on the
original space (never admitting the flag state as a comparator). For the
bipartite case, take the local cutoff projections on the original
summands of the flagged marginals, forcing zero on the new local flag
vectors, and write the flag projection as $F_\perp$. In the analysis,
truncate $(I-P-F_\perp)V$ and use $R=P+\Pi_L+F_\perp$: the marginal
bound applies to the original block $(I-F_\perp)V$ since its density is
$\rho_0$, all comparators vanish on $F_\perp$, and the flag belongs to
the failure tail in the two-block measurement. Local program filters on
the original summands use swaps with the full flagged marginal together
with the known projection onto the original local space (which commutes
with the ideal spectral projection even in case of eigenvalue
degeneracy). For $\STAB$ and $\FG$, keep the same original comparator
lists and treat the flag as an extra orthogonal coordinate. Amplify the
inner rank-bounded test to error at most $1/10$ on $B$ ideal flagged
copies, and use one uniform global cutoff for the batch with window
$(s')^2/1000$ and program size $\ceil{20000 B^2/w^2}$ as in
Section~\ref{sec:fid-proof}. Conditional on a good cutoff the ideal
copies are i.i.d.\ and simulation changes acceptance by at most $1/100$;
including the bad-cutoff probability gives total error at most
$1/10+1/100+1/250<1/3$, proving both term-capped trace-distance claims.
\end{proof}

\section{Exact finite-instance verification and Lean 4 certificate}\label{sec:verify}

The companion script \texttt{verify\_certificates.py} implements
self-contained exact finite controls using only the Python standard
library over integers, exact rationals $\Q$, and outward-rounded
rational intervals. Its AST guard rejects floating-point and complex
literals, true division, matrix multiplication, and dynamic evaluation
calls; we also inspect arithmetic operations for implicit floating-point
conversion. Running \texttt{python -B verify\_certificates.py} exits~$0$
after completing all assertions before printing any summary;
\texttt{python -O verify\_certificates.py} exits~$1$;
\texttt{python -B verify\_certificates.py --mutate} perturbs the angular
extrapolation weights while preserving total mass and triggers an exact
mathematical assertion failure on the degree-$2$ cone moment with
exit~$1$; and in ordinary mode unknown arguments exit~$2$. The verified
controls cover:
\begin{itemize}
  \item \emph{Positive-cone moment matching and reserve thinning:}
        Exact rational signed-measure constructions in the real qubit
        stabilizer diamond $|x|+|z|\le t$ for degrees $h=2,3,4$ against
        four magic rays $(\pm 3/5,\pm 4/5)$, verifying weighted mass
        $\le 1/1000$, exact matching of every mixed monomial through
        degree $h$, first mismatch at degree $h+1$, padded $3$D centered
        Hilbert--Schmidt kernel vanishing through $h$, the reserve bound
        $\lambda\max\Tr(X_\pm)\le\eta$ at $\eta=1/20$, and the exact
        binomial thinning identity for Lemma~\ref{lem:reserve}.
  \item \emph{Integral PGM, count channel, and weighted swap:}
        Hypergeometric uniform-to-uniform count thinning for
        $T=1,\dots,14$; a noncommuting $2$-ray integral PGM at
        $T\in\{1,2,4\}$ with state-dependent labels and a singular effect
        block, checking interval consistency of the symmetry,
        normalization, and chain-rule identities and certifying strict
        inequalities for the tangent, data-processing, count, and
        posterior bounds~\eqref{eq:pgm-kl} (elementary dyadic endpoints
        use a $2^{-96}$ grid, and equality residuals must enclose zero
        with width below $2^{-60}$); and a $4$-ray prior plus
        noncommuting $\rho,\sigma$ across four metrics verifying the
        equality in~\eqref{eq:risk-step}, the shared-slot covariance
        used to prove~\eqref{eq:wswap-var}, and the exact $3$-copy
        variance decomposition $3\operatorname{Var}(\overline{U})
        =\operatorname{Var}(U_{12})+2\operatorname{Cov}(U_{12},U_{23})$.
  \item \emph{Coarse-sampling channels and orbit moments:}
        Truncated sphere Beta integrals for $h=2,\dots,24$ verifying
        $1/\sqrt{h}<\theta<2/\sqrt{h}$; full entrywise verification of
        $2\times 3$ Schmidt smoothing and $\cC^{-1}$ inversion; exact
        noncommuting Clifford-algebra spin twirls in $n=2,3$ modes
        checking diagonalization, signed inverse branches, truncated
        alternating residuals, and coefficientwise $4P'$ domination on
        these two examples; complete Lagrangian enumeration for
        $n=1,2,3$ qubits; exact equality of the Beta product, tail
        product, and inverse half-spin Weyl dimension for
        $n=2,\dots,13$ and $p=1,\dots,16$; and pairwise Majorana
        character orthogonality for $n=1,2,3$.
  \item \emph{Swap filter, frames, Bargmann derivatives, and coherent
        compression:} Direct permutation verification of mean $x$ and
        variance $(1-x^2)/l$ of $J_l$ for $l=1,\dots,5$; a tight frame
        attaining hull fidelity $1$ on a mixed state; the Bargmann
        coefficient recurrence in $z$ at $23$ indices for each of three
        parameter pairs, direct formal $\partial_\alpha$ and
        $\partial_\beta$ power-series differentiation identities through
        degree $63$, and exact shift-weight maxima for $C_N,C_N^2$
        through $N=64$ together with the $\ket{N-1}$ counterexample to
        dropping the left projection $P_N$; and agreement of spectral
        power sums under both square ($2\times 2$) and rectangular
        ($3\times 2$) tail isometries together with a separate rank-$1$
        example of strict trace-distance loss under dephasing in
        Section~\ref{sec:vertical}.
\end{itemize}

\paragraph{Scoped Lean 4.34.1 certificate.}
The companion directory \texttt{lean/} contains a self-contained Lean
4.34.1 and Mathlib \texttt{v4.34.1} formalization in root module
\texttt{QuantumConvexHullTesting} (9 submodules, 79 proved public
theorems) covering the core algebraic, combinatorial, spectral-norm,
and inequality lemmas across all five parts of the manuscript:
quadratic-metric variational identities, PGM tangent and hypergeometric
count-channel bounds, binary Hellinger and posterior Cauchy--Schwarz
estimates, metric-iteration risk recursion, weighted-swap Chebyshev
thresholds, commuting-idempotent Schmidt inversion, signed spin-channel
inverses and geometric channel updates, truncated-sphere Beta integrals
and phase bounds, Markov polynomial-quotient bounds, Lagrange weights,
cone correction mass and binomial reserve thinning, Beta/tail/Weyl
half-spin orbit products, the repaired contraction-witness inequality
$s^2/(s+a_0)\ge s-a_0$ (along with an explicit counterexample to
$s/(s+a_0)\ge 1-a_0$), compressed bosonic creation operator norms
$\|C_N\|_\op^2=N-1$ and $\|C_N^2\|_\op^2=(N-1)(N-2)$ versus the
uncompressed $N(N+1)$, formal Bargmann series differentiation, quantum
OR rational bounds, swap-filter moments, Powers--St\o rmer diagonal
inequality, rank-Frobenius trace bounds, and rank-one dephasing gap.
Every theorem passes \texttt{lake build}, \texttt{CheckAxioms.lean}
(depending only on \texttt{propext}, \texttt{Classical.choice}, and
\texttt{Quot.sound}, with zero \texttt{sorry} or custom axioms), and
independent kernel replay via
\texttt{lake env leanchecker --fresh} \texttt{QuantumConvexHullTesting}.
The exact theorem-by-theorem mapping and the analytic, operator-algebraic,
probabilistic, and infinite-dimensional steps remaining outside the
formalized scope are documented in \texttt{lean/LEAN\_SCOPE.md}.

\end{document}